\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\divi}{div}
\newcommand{\mmax}{\mu_{H,\max}}
\newcommand{\Dpol}{D_\Delta}
\newcommand{\Dmin}{\Delta_{\min}}

\newcommand{\Rpol}{R_\Delta}
\newcommand{\cell}{c_H^{\mathrm{ell}}(X)}
\newcommand{\cprim}{c_H^{\mathrm{cub}}(X)}
\newcommand{\M}{\mathcal M}
\newcommand{\FPS}{F_E^{\mathrm{PS}}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\daH}{\delta_H^{\mathrm{abc}}}
\newcommand{\deH}{\delta_H^{\mathrm{ell}}}
\newcommand{\dpH}{\delta_H^{\mathrm{cub}}}
\usepackage{multicol}
\hypersetup{pdftitle={Geometric abc and Szpiro inequalities via cotangent bundles},
 pdfauthor={Xavier Roulleau}}
\title{Geometric \texorpdfstring{$abc$}{abc} and Szpiro inequalities via cotangent bundles}
\author{Xavier Roulleau}
\date{18 December 2026}

\begin{document}
\maketitle

\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{%

}
\endgroup

\begin{abstract}
Let $X$ be a smooth projective variety over an algebraically closed
field $k$ of characteristic zero and let $H$ be an ample divisor.
We prove that the optimal additive constant in the geometric $abc$
inequality is also the least $C$ for which the refined Szpiro inequality
$\deg_H\Dmin(E)\le 6(\deg_H F_E+C)$ holds for every elliptic curve
over $k(X)$ with nonconstant $j$-invariant, where $F_E$ is the
corrected conductor. The elliptic maximum is attained by a curve
with full rational two-torsion and semistable reduction in codimension one.
The $abc$ and elliptic defects are degrees of invertible subsheaves
of the cotangent bundle of $X$. Using Tan's correspondence for cubics, we express
their difference at a given $j$-invariant as the degree of an
explicit effective divisor. For $n=\dim X\ge2$ the
common constant is $-2H^n$ on smooth complete intersections with
Picard group generated by the hyperplane class, on principally
polarized complex abelian varieties of N\'eron--Severi rank one,
and on smooth complex Fano threefolds of Picard number one endowed
with their primitive polarization, except for the Mukai--Umemura
threefold, where the common constant is $-H^3=-22$.
We classify the rational functions attaining this value in terms
of the icosahedral quotient and Belyi maps.
On every simple complex abelian variety of dimension $g\ge2$,
we show that for every admissible triple of sections of $L$ with
radical $R$, the line bundle $\OO_X(R)\otimes L^{-1}$ is ample
and has at least $g$ independent sections.
For the principally polarized varieties above and for Fano
threefolds of genus ten, the common constant
is strictly smaller than the largest $H$-degree of an invertible
subsheaf of the cotangent bundle.
\end{abstract}

\section{Introduction}

A nonconstant rational function on a projective variety determines three divisors by taking the fibres over the marked points \(0,1,\infty\) of the projective line. An elliptic curve over the function field determines a discriminant and a conductor. The geometric \(abc\) and Szpiro inequalities bound the corresponding degrees. We ask how the
best bounds compare when both the base and its polarization
are fixed. A common upper bound need not be sharp for either problem.

Tan's study of triple covers \cite[Proposition~1.2 and p.~147]{Tan}
suggests how to compare them. For sections $s,t$ of the second and
third powers of a line bundle, the cubic $w^3+3sw+2t$ gives both
the relation $s^3+t^2=\Delta$, with polynomial discriminant
$-108\Delta$, and the elliptic equation $y^2=w^3+3sw+2t$ when
$\Delta\ne0$. After cancelling the common divisor of $s^3$ and $t^2$
one obtains a triple $a+b=c$ related to the usual elliptic
$j$-invariant by
\[
             \frac ac=\frac{s^3}{s^3+t^2}=\frac{j}{1728}.
\]
Cancellation affects the degrees that occur in the two inequalities. We quantify this effect, then construct elliptic curves realizing the optimal bound on the original base.

The same correspondence underlies the arithmetic study of the
$abc$ conjecture over $\QQ$ in our companion paper \cite{Roulleau}.
There the index of a cubic order in $\QQ(\sqrt[3]{2})$ plays a role
analogous to that of the index divisor in Section~\ref{sec:weighted}.

\subsection*{Two optimization problems}
Throughout, $X$ is a smooth integral projective variety of dimension
$n\ge1$ over an algebraically closed field $k$ of characteristic zero.
Let $H$ be an ample Cartier divisor and put $K=k(X)$. Write
$\deg_H D=D\cdot H^{n-1}$ for a divisor and
$\deg_H L=\deg_H c_1(L)$ for a line bundle. We denote the canonical class by $K_X$.
We use tensor powers for line bundles and occasionally write
$D\sim mL$ for $\OO_X(D)\simeq L^m$.

\begin{definition}[Admissible triples and the $abc$ defect]\label{def:abc}
An \emph{admissible triple} consists of three nonzero sections $a,b,c$
of a nontrivial line bundle $L$ satisfying $a+b=c$ and having no
common divisorial component. Write $A,B,C$ for their zero divisors
and $R=(A+B+C)_{\red}$ for the radical. The height is $h=\deg_H L$
and the degree of the radical is $r=\deg_H R$. We call the difference
$\daH(a,b,c)=h-r$ the $abc$ \emph{defect} and put
\[
            c_H^{\mathrm{abc}}(X)=\sup_{(a,b,c)}\daH(a,b,c),
\]
allowing the admissible triples and $L$ to vary.
\end{definition}

Equivalently, one can range over nonconstant
functions $f=a/c$ in $K$. Indeed, if $C$ is the pole divisor of $f$
and $c$ the canonical section of $\OO_X(C)$, take $a=fc$ and
$b=(1-f)c$. Conversely, for any admissible triple, $a$ and $c$ have no common
prime divisor. Thus the pole divisor of $a/c$ is $C$ and the
construction recovers the triple up to isomorphism. We write
$\daH(f)$ for its defect. Thus $c_H^{\mathrm{abc}}(X)$ is the
optimal additive constant in the geometric $abc$ inequality
\begin{equation}\label{eq:sharpABC}
 \deg_H L\leq \deg_H R+c_H^{\mathrm{abc}}(X).
\end{equation}

\begin{definition}[Corrected conductor and elliptic defect]\label{def:elliptic}
For an elliptic curve $E/K$ with nonconstant $j$-invariant, let
$\Dmin(E)$ and $\mathfrak f_E$ be the minimal discriminant and
conductor divisors on $X$. All reduction types are taken at prime
divisors and are understood geometrically. Let $B_E$ be the reduced
sum of the primes of types $II,III,IV,I_0^*$ and put
$F_E=\mathfrak f_E-B_E$, the
corrected conductor. Define the \emph{elliptic defect} and its supremum by
\[
  \deH(E)=\tfrac16\deg_H\Dmin(E)-\deg_H F_E,\qquad
  \cell=\sup_{j(E)\notin k}\deH(E).
\]
\end{definition}
With this normalization, both defects are degrees of
invertible subsheaves of the cotangent bundle $\Omega_X^1$,
and are therefore bounded above by its maximal
Harder--Narasimhan slope $\mmax(\Omega_X^1)$. Our first theorem shows that the two optimal
constants coincide.

\begin{theorem}[Equality of the optimal constants]\label{thm:main}
For every $(X,H)$ as above both suprema are attained and
\begin{equation}\label{eq:optima}
  c_H^{\mathrm{abc}}(X)=\cell.
\end{equation}
The elliptic maximum is attained by a curve with full rational
two-torsion, semistable in codimension one.
The maximum is unchanged if $F_E$ is replaced by $\mathfrak f_E$ in  in the definition of $\deH(E)$.
\end{theorem}

In particular, the optimal constant in the refined Szpiro
inequality
\begin{equation}\label{eq:sharpSzpiro}
 \deg_H\Dmin(E)\leq
 6\bigl(\deg_H F_E+c_H^{\mathrm{ell}}(X)\bigr)
\end{equation}
is determined by the geometry of the fibres of rational
functions on $X$ over three marked points of the
projective line.
On a curve of genus $g$, the classical function-field
$abc$ inequality gives $c_H^{\mathrm{abc}}(X)\leq 2g-2$.
By Theorem~\ref{thm:main}, substituting this bound in
\eqref{eq:sharpSzpiro} recovers the refined Szpiro
inequality of Hindry and Silverman 
\cite[Theorem~5.1, (30)]{HS}.
In higher dimension the intrinsic bound can be strictly stronger
than the one obtained by restricting to a general curve section,
as we show for nonlinear complete intersections in Section~\ref{sec:ci}.

To compare the two defects for a given $E$, consider the rational
map $J=j(E)/1728:X\dashrightarrow\PP^1$. Its three marked fibres
are the zeros of $J$, the zeros of $1-J$ and the poles of $J$.
The radical counts each prime component just once. The multiplicities
in the first two fibres determine how much is lost in passing
from the $abc$ defect of $J$ to the elliptic defect of $E$.
Theorem~\ref{thm:szpiro} gives the exact identity
\begin{equation}\label{eq:introQ}
                 \deH(E)=\daH(J)-\deg_H Q_J .
\end{equation}
A component of multiplicity $e$ in the zero divisor of $J$
contributes $\lfloor(e-1)/3\rfloor$ to $Q_J$. In the zero divisor
of $1-J$ the contribution is $\lfloor(e-1)/2\rfloor$.
Thus $Q_J$ is effective and the poles contribute nothing.
The comparison comes from an inclusion of line
bundles and also gives the optimal constant for primitive cubic
equations. In the other direction, the Frey curve with roots
$0,a^2,b^2$ realizes the elliptic maximum whenever the triple is
optimal. The additional fibre $a-b=0$ is necessarily reduced for
such a triple.

\subsection*{Geometric computation of the common constant \(c_H^{\mathrm{abc}}(X)=c_H^{\mathrm{ell}}(X)\)}
To bound the common constant, we compare the two defects with the
largest $H$-degree $m_H(\Omega_X^1)$ of an invertible subsheaf of
the cotangent bundle. Let $\M$ be the line bundle of invariant
differentials of the minimal models of $E$ in codimension one.
Since $\M^{12}\simeq\OO_X(\Dmin(E))$, the elliptic defect is
the degree of $\M^2(-F_E)$, just as the $abc$ defect is the degree
of $L(-R)$. Proposition~\ref{prop:abc} and Theorem~\ref{thm:szpiro}
give the respective injections
\[
 L(-R)\hookrightarrow\Omega_X^1,\qquad
 \M^2(-F_E)\hookrightarrow\Omega_X^1.
\]
The first is the classical logarithmic pullback for $\PP^1$ with
three marked points \cite[Lemma~4.3]{BartschJ}. At the generic
point of $X$, its image is generated by $df$ for $f=a/c$.
This restriction can make the optimal constant strictly smaller
than $m_H(\Omega_X^1)$.

We compute the common constant in three classes of examples.
In the Fano case, $V_d$ denotes a smooth complex threefold with
$\Pic(X)=\ZZ H$, $H=-K_X$ ample and $H^3=d$.
Write $X_{\rm MU}$ for the Mukai--Umemura threefold, a member
of the family $V_{22}$ of genus twelve.

\begin{theorem}[Geometric values of the common constant]\label{thm:values}
Suppose $n\ge2$ and let $(X,H)$ satisfy one of the following conditions.
\begin{enumerate}
\item $X$ is a smooth complete intersection in projective space,
$H$ is its hyperplane class and $\Pic(X)=\ZZ H$.
\item $(X,H)$ is a principally polarized complex abelian variety
with $\NS(X)=\ZZ[H]$.
\item $X$ is a smooth complex Fano threefold of Picard number one
and $H$ is the ample generator of $\Pic(X)$.
\end{enumerate}
Then
\begin{equation}\label{eq:values}
 c_H^{\mathrm{abc}}(X)=\cell=
 \begin{cases}
 -H^3=-22 & \text{if } X\simeq X_{\rm MU},\\
 -2H^n & \text{otherwise}.
 \end{cases}
\end{equation}
For complete intersections and for Fano threefolds outside the families
$V_{18}$ and $V_{22}$, the common constant equals $m_H(\Omega_X^1)$.
Equality also holds on $X_{\rm MU}$. In the abelian case and
on $V_{18}$ the bound is strict, with $m_H(\Omega_X^1)$ equal to
$0$ and $-18$, respectively.
\end{theorem}

The abelian case illustrates why the upper bound
$m_H(\Omega_X^1)$ need not be optimal. Since the
cotangent bundle is trivial, this bound gives only
$h-r\le 0$. Put $N=\OO_X(R)\otimes L^{-1}$.
The cotangent injection yields a nonzero section of
\[
  \Omega_X^1\otimes N\simeq N^{\oplus g},
\]
hence $g$ sections of $N$. We show in
Theorem~\ref{thm:ab} that if $X$ is a simple complex
abelian variety of dimension $g\ge 2$, these sections
are linearly independent. In particular, $N$ is
effective and nontrivial, hence ample. 
A principal polarization has only one section.
Thus, if $[H]$ generates $\NS(X)$ and $H$ is principal,
the class of $N$ must be at least $2[H]$.
This gives $h-r\leq -2H^g$. Moreover, two translates
of a theta divisor by two-torsion points realize
equality (Corollary~\ref{cor:ppav}).

On a complete intersection, Tan's inverse construction gives an
irreducible cubic realizing equality simultaneously in the polynomial
discriminant and index bounds (Example~\ref{ex:tan}).
On $V_{18}$ we obtain
\[
             c_H^{\mathrm{abc}}(V_{18})=-36<-18=m_H(\Omega_{V_{18}}^1).
\]
Here the obstruction is the non-integrability of the twisted one-form
studied by Jahnke and Radloff \cite{JR}
(Corollary~\ref{app:cor:fano18}).

For Fano threefolds, in genus twelve the common constant is $-44$ except on
$X_{\rm MU}$, where a pencil in $|6H|$ attains the cotangent
bound $-22$. This pencil defines the rational quotient by a Borel
subgroup of $\operatorname{Aut}^0(X_{\rm MU})$. We describe all
optimal functions on $X_{\rm MU}$ in Corollary~\ref{cor:MUoptimal}.

\subsection*{Background and organization}
The arithmetic comparison between $abc$ and Szpiro goes back to
the Frey construction \cite{Frey,SilvermanArithmetic}. On the geometric
side Shioda \cite[Theorem~4.2]{Shi} applies polynomial $abc$ after
cancelling the common factor of a cube and a square. On complex curves
the count of points above three values in Kloosterman's proof
\cite[Proposition~6.2 in the preprint]{Klo} gives the
inequality underlying \eqref{eq:introQ} for a suitable twist.
We explain this connection in Remark~\ref{rem:klo}.

The paper is organized as follows: Sections~\ref{sec:abcgeom} and~\ref{sec:weighted} compare the additive
and cubic differentials. Section~\ref{sec:szpiro} passes to minimal
elliptic equations. Section~\ref{sec:optimum} proves
Theorem~\ref{thm:main}, and Section~\ref{sec:optimal} proves
Theorem~\ref{thm:values}. Section~\ref{sec:classical} treats classical bounds
and pencils. Appendix~\ref{sec:ps} compares $F_E$ on curves with
the effective conductor of Pesenti and Szpiro.
Even within a single Kodaira type their conductor can vary with
the ramification of $J$ (Proposition~\ref{prop:effective}). 
A list of notation is at the end of the paper. 

\section{The cotangent inequality for triples}\label{sec:abcgeom}

We recall that for an admissible triple $a,b,c$ of sections of $L$, the associated divisors
 $A,B,C$ have pairwise disjoint prime supports. If
$b/a$ were constant, all three zero divisors would coincide and
hence vanish, contradicting the nontriviality of $L$.

For a torsion-free sheaf $\mathcal V$ define its slope by
$\mu_H(\mathcal V)=\deg_H c_1(\mathcal V)/\operatorname{rk}\mathcal V$.
Let $\mmax(\mathcal V)$ be the slope of the first factor of the
Harder--Narasimhan filtration, i.e. the largest slope of a nonzero
subsheaf.

\begin{definition}[Rank-one degree bound]\label{def:rankone}
For a locally free sheaf $\mathcal V$ of positive rank, put
\[
 m_H(\mathcal V)=\max_{N\hookrightarrow\mathcal V}\deg_H N,
\]
where $N$ ranges over invertible subsheaves.
\end{definition}

For $\mathcal V$ locally
free of positive rank, $\mathcal V(mH)$ has a nonzero section for
$m$ sufficiently large. Thus the set is nonempty, and its integral
degrees are bounded above by
$\mmax(\mathcal V)$.

\begin{proposition}[Cotangent $abc$ inequality]\label{prop:abc}
Every admissible triple gives an injective sheaf morphism
\begin{equation}\label{eq:fundamental}
 L(-R)\hookrightarrow\Omega_X^1.
\end{equation}
Consequently,
\begin{equation}\label{eq:abc}
 h-r\leq m_H(\Omega_X^1)\leq\mmax(\Omega_X^1).
\end{equation}
\end{proposition}
\begin{proof}
The loss of multiplicity on replacing $A+B+C$
by $R$ is controlled by the logarithmic differential of the nonconstant rational
function $b/a$. Multiplying it by the section $ab$ of $L^2$, we obtain
\begin{equation}\label{eq:pencilForm}
  \omega=ab\,d\log(b/a)=a\,db-b\,da.
\end{equation}
The first expression defines a rational section of
$\Omega_X^1\otimes L^2$, and the second shows that it is regular
in every local trivialization of $L$. Thus $\omega$ is a global
section, which is nonzero because $b/a$ is nonconstant.
If $P$ is a component of $A$ of multiplicity $e$, write locally
$a=t^eu$ with $u$ a unit and $t$ a uniformizer. Then $b$ is a unit
and $\omega$ is divisible by $t^{e-1}$. The same argument applies to $B$,
and to $C$ because $a\,db-b\,da=a\,dc-c\,da$. Thus $\omega$ vanishes along
$A+B+C-R$. Since $A+B+C\sim3L$, division by this effective divisor gives
a nonzero section of $\Omega_X^1\otimes L^{-1}(R)$. Equivalently, it gives the injective sheaf morphism
\eqref{eq:fundamental}.
We remark that no smoothness of the zero divisors and no base-point-free hypothesis is
needed. The calculation is in codimension one, and sections extend across
codimension at least two because the target sheaf is locally free.

By \eqref{eq:fundamental} and the definition of $m_H$,
we have $h-r=\deg_H L(-R)\leq m_H(\Omega_X^1)$.
Since $m_H(\Omega_X^1)\leq\mmax(\Omega_X^1)$,
this proves \eqref{eq:abc}.
\end{proof}

In local coordinates the rational form giving the map is
\begin{equation}\label{eq:alpha}
           \alpha=\frac{a\,db-b\,da}{abc}.
\end{equation}
It is valued in $L^{-1}$ and has at most simple poles along $R$.
It describes the pullback of $\Omega^1_{\PP^1}(\log(0+1+\infty))
\simeq\OO_{\PP^1}(1)$ by $a/c$, followed by twisting by $-R$.
The proposition is thus a consequence of classical
logarithmic pullback; see \cite[Lemma~4.3]{BartschJ}.
The cancellation of excess multiplicities in the pencil
form also occurs in the work of Pereira and Yuzvinsky
\cite[\S2.2, (i)--(ii)]{PY} on completely reducible
fibres of pencils in projective space.
We include the direct proof because the explicit
form $\alpha$ will be used in the comparison with
primitive cubic equations and in the computation
of the optimal constants.

If $\Omega_X^1$ is $H$-semistable its maximal slope is
$K_X\cdot H^{n-1}/n$. On a curve of genus $g$ it is $2g-2$. 
In general, \eqref{eq:abc} shows that the supremum
$c_H^{\mathrm{abc}}(X)$ is attained, even when
it is negative.

\section{Primitive cubics and Tan's correspondence}\label{sec:weighted}

There are two ways to attach a differential to a cubic equation.
One can differentiate its coefficients with their natural weights,
or first pass to Tan's triple and use Proposition~\ref{prop:abc}.
The direct calculation controls the entire polynomial discriminant.
Comparing the two calculations will give the effective divisor
in \eqref{eq:introQ}.

\subsection{The weighted differential}

Let $M$ be a nontrivial line bundle on $X$ and take nonzero sections
$s\in H^0(X,M^2)$ and $t\in H^0(X,M^3)$. Writing $w$ for the fibre coordinate of the total space of $M$,
we consider the cubic
\begin{equation}\label{eq:cubic}
 w^3+3sw+2t=0.
\end{equation}
Its discriminant equals
$-108(s^3+t^2)$, as a section of $M^6$. 
\begin{definition}[Primitive cubic]\label{def:primitive}
The cubic equation (or the pair $(s,t)$)  is called
\emph{primitive} (or minimal in the sense of Tan) if there is no
prime divisor along which $s$ vanishes to order at least two and
$t$ to order at least three. 
\end{definition}
In such case it is impossible to
remove a common factor from the local generator $w$ in codimension
one. We assume that the pair $(s,t)$ is primitive.
Since $M$ is nontrivial, primitivity implies
that $s^3/t^2$ is nonconstant.

\begin{definition}[Cubic defect]\label{def:cubicdefect}
Put $\Delta=s^3+t^2$, $\Dpol=\divi(\Delta)$ and $\Rpol=(\Dpol)_{\red}$, the reduced divisor. After the elliptic and $abc$ defects,  we define the \emph{cubic defect} by
\begin{equation}\label{eq:cubdef}
 \dpH(s,t)=\tfrac16\deg_H\Dpol-\deg_H\Rpol
          =\deg_H M-\deg_H\Rpol ,
\end{equation}
(we recall that $\Dpol\sim6M$). Write $\cprim$ for its supremum over all primitive pairs, allowing
$M$ to vary and admitting both reducible and irreducible cubics.
\end{definition}

As we will show, the cubic defect measures the degree of the invertible
subsheaf $M(-\Rpol)$ of the cotangent bundle.
It provides an intermediate quantity between the
$abc$ defect and the elliptic defect: we will see
that the former differs from the cubic defect by
an effective correction, whereas the latter coincides
with it for the primitive cubic associated with
an elliptic curve. The cubic defect is also useful
in the study of the ramification and the index
divisor of triple covers.

\begin{proposition}[Primitive cubic equations]\label{prop:weighted}
Under these assumptions there is an injection
$M(-\Rpol)\hookrightarrow\Omega_X^1$. Consequently,
\begin{equation}\label{eq:weighted}
 \tfrac16\deg_H \Dpol
 \leq\deg_H \Rpol+m_H(\Omega_X^1)
 \leq\deg_H \Rpol+\mmax(\Omega_X^1).
\end{equation}
\end{proposition}
\begin{proof}
As in the proof of Proposition~\ref{prop:abc},
we start from the logarithmic differential
of a nonconstant rational function. In this
weighted setting, the natural function is
$t^2/s^3$. Multiplying its logarithmic
differential by $st$, we obtain
\begin{equation}\label{eq:weightedForm}
  \eta=st\,d\log(t^2/s^3)=2s\,dt-3t\,ds.
\end{equation}
The first expression defines a rational section of
$\Omega_X^1\otimes M^5$, and the second shows that it is regular
in every local trivialization of $M$. Thus $\eta$ is a global section.
Since $s^3/t^2$ is
nonconstant, we have $\eta\neq0$. Let us prove that $\eta$ vanishes
along $\Dpol-\Rpol$.

At a prime divisor $P$ of $\Dpol$ where $s,t$
are units, let $e=v_P(\Delta)$. Since $\Delta$ vanishes to order
$e$ along $P$, $d\Delta$ vanishes to order at least $e-1$.
As $t$ is a unit, the identity
$t\eta=s\,d\Delta-3\Delta\,ds$ implies that $\eta$
vanishes to order at least $e-1$ along $P$. If both $s$ and $t$ vanish,
write $u=v_P(s)$ and $v=v_P(t)$. Primitivity implies $u\leq1$ or $v\leq2$.
Equality $3u=2v$ would require $u\geq2$ and $v\geq3$, so it is
excluded. If $u=1$, then $\min(3,2v)\leq1+v$. If $u\geq2$,
then $v\leq2$ and $2v\leq u+v$. It follows in either case that
$\min(3u,2v)\leq u+v$. The order of $\Delta$ is
$\min(3u,2v)$ and that of $\eta$ is at least $u+v-1$. This gives
the required vanishing. Since $\Dpol\sim6M$, division by
$\Dpol-\Rpol$ gives the injection, and then the inequality.
\end{proof}
The proof bounds the discriminant multiplicities directly and
uses only the primitivity of the coefficient pair. It does not
require that the cubic equation already define a normal cover.

\begin{remark}[The weighted projective line]\label{rem:weightedprojective}
The two differential constructions have a common interpretation in
terms of Euler vector fields. In homogeneous coordinates $x,y$ on
$\PP^1$, contraction of $dx\wedge dy$ with
$x\partial_x+y\partial_y$ gives $x\,dy-y\,dx$. This form
trivializes $\Omega_{\PP^1}^1(2)$, and its pullback by the
rational map $[a:b]$ gives the twisted differential of
Proposition~\ref{prop:abc} on the locus where the map is defined.
If $D_0$ is the divisor of the three marked points, defined by
$xy(x+y)=0$, then $\omega_{\PP^1}(D_0)\simeq\OO_{\PP^1}(1)$.

For the primitive cubic data, consider the weighted projective line
$\mathcal P=\PP(2,3)$ as a smooth quotient stack, with coordinates
$u,v$ of weights two and three. The weighted Euler vector field is
$2u\partial_u+3v\partial_v$. Its contraction with $du\wedge dv$ is
$2u\,dv-3v\,du$, a nowhere vanishing section of
$\omega_{\mathcal P}\otimes\OO_{\mathcal P}(5)$.
Consequently $\omega_{\mathcal P}\simeq\OO_{\mathcal P}(-5)$.
The reduced discriminant divisor $D$ defined by $u^3+v^2=0$
has weighted degree six, so $
 \omega_{\mathcal P}(D)\simeq\OO_{\mathcal P}(1),
$
just as for the ordinary projective line with three marked points.
The weighted map determined by $(M,s,t)$ pulls back
$\OO_{\mathcal P}(1)$ to $M$ and the weighted Euler form to $\eta$
on the open set where $s,t$ do not vanish simultaneously.
Unlike the ordinary case, primitivity does not exclude common
divisorial zeros of $s$ and $t$. The calculation at these divisors
in the proof of Proposition~\ref{prop:weighted} is therefore essential
for obtaining the injection on all of $X$.
\end{remark}

\subsection{The correction from the common divisor}\label{sec:comparison}

Let $(M,s,t)$ be primitive cubic data as above. 
Following Tan \cite[Proposition~1.2]{Tan},
write $S=\divi(s)$, $T=\divi(t)$ and take
the coefficientwise minimum $G=\min(3S,2T)$.
If $\gamma$ denotes the canonical section of
$\OO_X(G)$, set
\begin{equation}\label{eq:tan}
  L=M^6(-G),\qquad (a,b,c)=(s^3/\gamma,t^2/\gamma,\Delta/\gamma).
\end{equation}
These sections have no common divisorial component, and $a/b$ is
nonconstant. Thus the triple is admissible. Tan studies the integral triple
covers defined by \eqref{eq:cubic}. The cancellation in \eqref{eq:tan} also makes sense for
a split cubic, a case needed in Section~\ref{sec:optimum}.

Write $J=a/c$ and let $R=(A+B+C)_{\red}$ be the radical of this triple.

\begin{definition}[Correction divisor]\label{def:correction}
For any
nonconstant $J\in K$, the divisors over $0,1,\infty$ are understood
on the domain of $J:X\dashrightarrow\PP^1$ and then closed in $X$.
For a prime $P$ above a marked value let $e_P$ denote its multiplicity
in that fibre. Define the effective divisor 
\begin{equation}\label{eq:Q}
 Q_J=\sum_{P\mid J^*(0)}\left\lfloor\frac{e_P-1}{3}\right\rfloor P
    +\sum_{P\mid J^*(1)}\left\lfloor\frac{e_P-1}{2}\right\rfloor P .
\end{equation}
\end{definition}
Recall that $\Rpol=(\Dpol)_{\red}$, whereas $R=(A+B+C)_{\red}$.

\begin{theorem}[Comparison for a primitive cubic]\label{thm:comparison}
For the triple \eqref{eq:tan}, the injection of
Proposition~\ref{prop:weighted} factors as
\begin{equation}\label{eq:factor}
 M(-\Rpol)\ \xrightarrow{\ st/\gamma\ }\ L(-R)\
                    \xrightarrow{\ \alpha\ }\ \Omega_X^1 .
\end{equation}
The first map has zero divisor $Q_J$. In particular,
\begin{equation}\label{eq:comparison}
 \dpH(s,t)=\daH(J)-\deg_H Q_J\le c_H^{\mathrm{abc}}(X)-\deg_H Q_J .
\end{equation}
The two defects coincide precisely when every
component of $J^*(0)$ has multiplicity at most three
and every component of $J^*(1)$ has multiplicity
at most two.
\end{theorem}

\begin{proof}
With $\eta$ as in \eqref{eq:weightedForm}, the injection
in Proposition~\ref{prop:weighted} is given by
$\kappa=\eta/\Delta$,
a rational one-form with values in $M^{-1}$.  Since
$b/a=t^2/s^3$ and $c=\Delta/\gamma$, the form $\alpha$  in \eqref{eq:alpha}
satisfies
\begin{equation}\label{eq:forms}
 \alpha=\frac{d\log(b/a)}{c}
        =\frac{\gamma}{st}\,\frac{2s\,dt-3t\,ds}{\Delta}
        =\frac{\gamma}{st}\,\kappa .
\end{equation}
Thus the rational map between $M(-R_\Delta)$ and $ L(-R)$ must be multiplication
by $st/\gamma$. As a rational section of $L\otimes M^{-1}$ this has
divisor $S+T-G$. Including the two boundary twists, its divisor is
\begin{equation}\label{eq:boundaries}
               S+T-G+\Rpol-R .
\end{equation}
Let us compute its coefficient at each prime $P$. Write
$u=v_P(s)$ and $v=v_P(t)$.

If $u=v=0$, the radicals agree at $P$ and the coefficient is zero,
including at poles of $J$. If $u>0$ and $v=0$, the section $\Delta$
is a unit and $P$ lies over $0$ with $e_P=3u$. The coefficient is
$u-1=\lfloor(e_P-1)/3\rfloor$. Similarly $u=0$ and $v>0$ give a
prime over $1$ with $e_P=2v$ and coefficient $v-1$.

Suppose $u,v>0$. By primitivity $3u\ne2v$, so $\Delta$ has order
$\min(3u,2v)$ and both radicals contain $P$. The coefficient in
\eqref{eq:boundaries} is $u+v-\min(3u,2v)$.
If $3u>2v$, then $v=1$ or $2$, and $P$ lies over $0$ with
$e_P=3u-2v$. In this case
\[
  \left\lfloor\frac{3u-2v-1}{3}\right\rfloor=u-v .
\]
If $2v>3u$, then $u=1$, and $P$ lies over $1$ with $e_P=2v-3$.
Here $\lfloor(e_P-1)/2\rfloor=v-2$. In each case this is exactly
the coefficient in \eqref{eq:boundaries}.

We have thus identified \eqref{eq:boundaries} with $Q_J$.
Its effectivity proves regularity of the first map in
\eqref{eq:factor}, and \eqref{eq:forms} identifies the composite.
Taking degrees gives \eqref{eq:comparison}. Since every nonzero
effective divisor has positive $H$-degree, equality of the defects
is equivalent to $Q_J=0$, as asserted.
\end{proof}

The correction depends only on the two distinguished fibres of $J$.
Ramification over other values plays no role in the comparison.

\begin{example}[Unbounded correction]\label{ex:correction}
On $\PP^1$ take $M=\OO(m)$, $s=u^{2m}$ and
$t=v^{3m}$ for $m\geq1$.
Then $J=u^{6m}/(u^{6m}+v^{6m})$ and
\[
 Q_J=(2m-1)[u=0]+(3m-1)[v=0].
\]
The associated triple is optimal, with $abc$ defect
$-2$, whereas the cubic defect is $-5m$.
Thus the correction can be arbitrarily large even
for optimal triples. On the complex projective line, the numerical
inequality also follows from Shioda's degree bounds
\cite[Theorem~4.2]{Shi}.
\end{example}

\subsection{The discriminant of the normalization and the index divisor}
Assume that the cubic is irreducible over $k(X)$ and let
$\pi:Y\to X$ be the normalization of the associated
degree-three cover. Let $B_2$ and $B_3$ be the reduced
branch divisors corresponding to simple and total
ramification, respectively. Define the \emph{index divisor}
$I$ by taking its coefficient at each prime divisor $P$
to be the length over $\OO_{X,P}$ of the quotient of
the integral closure of $\OO_{X,P}[w]$ by $\OO_{X,P}[w]$.
The classical discriminant--index formula and the
formula for the tame different
\cite[Chapter~III]{SerreLocal} give
\begin{equation}\label{eq:discindex}
 \Dpol=B_2+2B_3+2I.
\end{equation}
Set $b_i=\deg_H B_i$ for $i=2,3$, and let $u$ be the degree of the
reduced part of $\Supp(I)$ outside the branch divisor. Then
$\deg_H\Rpol=b_2+b_3+u$. Theorem~\ref{thm:comparison} bounds the
non-normality of the chosen cubic model as follows.

\begin{corollary}\label{cor:index}
For an irreducible primitive cubic with normalized invariant
$J=s^3/\Delta$, one has
\begin{equation}\label{eq:indexbound}
 \deg_H I\le 3u+\tfrac52 b_2+2b_3+3c_H^{\mathrm{abc}}(X)-3\deg_H Q_J .
\end{equation}
\end{corollary}
\begin{proof}
Substituting \eqref{eq:discindex} in \eqref{eq:cubdef} gives
$\dpH(s,t)=\deg_H I/3-5b_2/6-2b_3/3-u$.
Apply \eqref{eq:comparison} and solve for $\deg_H I$.
\end{proof}
The example in Section~\ref{sec:ci} will give equality with a
nonzero index divisor. This requires an integral cubic, a condition
which is unnecessary for the comparison of $M(-\Rpol)$ and $L(-R)$.

\section{Minimal elliptic equations and the Szpiro inequality}\label{sec:szpiro}

Let $E/K$ be an elliptic curve with nonconstant $j$-invariant.
Our aim is to apply Theorem~\ref{thm:comparison} to $J=j(E)/1728$.
The cubic in a minimal Weierstrass equation need not be primitive.
Dividing its coefficients by the square and cube of a parameter
amounts to a quadratic twist. Dividing by the fourth and sixth
powers gives an isomorphic elliptic curve. We first keep track of
the primes where a twist is needed.

\subsection{Minimality and quadratic twists}
Since the residue characteristic at every prime divisor of $X$
is zero, a short integral Weierstrass equation is minimal exactly
when the orders of its two coefficients are not simultaneously at
least four and six. Let $E/K$ be an elliptic curve with $j(E)\notin k$.
Write $E$ in short Weierstrass form
$y^2=w^3+3s_Ew+2t_E$ with $s_E,t_E\in K$.
For each prime divisor $P$ of $X$, choose a minimal equation by
scaling $w$ and $y$ by the square and cube of a suitable power of
a local parameter. The invariant differential of a local minimal equation is determined
up to a unit, and its span over the local discrete valuation ring
is a rank-one lattice in $H^0(E,\Omega^1_{E/K})$. These lattices at
all prime divisors determine the line bundle $\M$ of
invariant differentials, also called the Hodge line bundle. The
resulting rank-one reflexive sheaf is
invertible since $X$ is smooth. More explicitly, if $v_P$ is the normalized valuation, put
\[
 m_P=\min\{\lfloor v_P(s_E)/4\rfloor,
                     \lfloor v_P(t_E)/6\rfloor\}.
\]
Only finitely many $m_P$ are nonzero, and the line bundle is
$\M=\OO_X(-\sum_P m_P P)$. Indeed, if $\pi$ is a uniformizer,
the change $w=\pi^{2m_P}w'$, $y=\pi^{3m_P}y'$ gives a minimal
equation with invariant differential $\pi^{m_P}dw/(2y)$.
The orders of the induced
sections of $\M^4$ and $\M^6$ are precisely
$v_P(s_E)-4m_P$ and $v_P(t_E)-6m_P$. Nonconstancy of $j$ ensures
that both coefficients are nonzero. We use $s_E,t_E$ also to
denote these global sections. They extend uniquely because $X$
is smooth and the omitted set has codimension at least two.
The minimal discriminant divisor $\Dmin(E)$ is the zero divisor
of $-1728(s_E^3+t_E^2)$ as a section of $\M^{12}$.
Thus $\Dmin(E)\sim12\M$.

\begin{definition}[Quadratic twist divisor]\label{def:twist}
Let $\Theta$ be the reduced divisor of primes at which the orders of
$s_E,t_E$, viewed as sections of $\M^4$ and $\M^6$, are at least two and
three, respectively. If $\tau$ is the canonical section of
$\OO_X(\Theta)$, put
\begin{equation}\label{eq:primitive}
 M=\M^2(-\Theta),\qquad s=s_E/\tau^2,\qquad t=t_E/\tau^3.
\end{equation}
\end{definition}
The pair $(s,t)$ is primitive by minimality of
the Weierstrass equation in codimension one. The nonconstancy of $J=s^3/(s^3+t^2)$ ensures
that $M$ is nontrivial. We are therefore in the
setting of Section~\ref{sec:weighted}, with
$\Dpol=\divi(s^3+t^2)$.
The factor $\tau^6$ in $s_E^3+t_E^2$ gives
\begin{equation}\label{eq:twist}
 \M^2\simeq M(\Theta),\qquad
 \Dmin(E)=\Dpol+6\Theta.
\end{equation}
These identities apply whether or not the nonzero two-torsion
cover of $E$ is irreducible. If it is irreducible, the discriminant--index identity \eqref{eq:discindex} gives the further decomposition
$\Dmin(E)=B_2+2B_3+2I+6\Theta$.

Conversely, fix primitive cubic data $(s,t)$ with nontrivial coefficient
bundle $M$. Let $\Theta$ be any reduced
effective divisor such that $M(\Theta)$ admits a square root $\M$.
If $\tau$ is the canonical section of $\OO_X(\Theta)$, then $\tau^2s$ and
$\tau^3t$ are sections of $\M^4$ and $\M^6$.
After a rational trivialization, they give an elliptic curve
over $K$. Away from $\Theta$, the coefficients are primitive. At a
prime of $\Theta$, their orders have been increased by two and three,
so primitivity prevents a further scaling by fourth and sixth
powers. The elliptic equation is therefore minimal in codimension
one and has discriminant divisor $\Dpol+6\Theta$.

Such a $\Theta$ always exists. Take a sufficiently ample line bundle $N$
and a general member of $|N^2\otimes M^{-1}|$. This member is reduced
by Bertini, and $M(\Theta)\simeq N^2$. One can take $\Theta=0$ precisely when
$M$ has a square root.

\subsection{Reduction types and the corrected conductor}\label{sec:types}

Recall that $\Rpol=(\Dpol)_{\red}$. The sum $\Rpol+\Theta$ can
be read directly from the reduction type
of $E$ at each prime. In residue characteristic zero, the
primitive pairs of orders correspond to good or multiplicative
reduction, or to additive types $II$, $III$ and $IV$. Indeed,
if at least one short coefficient is a unit, a vanishing
polynomial discriminant forces both to be units and gives
multiplicative reduction. If both coefficients vanish, then
primitivity and the short Weierstrass classification give
$II$ when $v_P(t)=1$, $III$ when $v_P(s)=1$ and $v_P(t)\geq2$,
and $IV$ when $v_P(s)\geq2$ and $v_P(t)=2$.
The local quadratic twist of these types is obtained by adding
two and three to the coefficient orders and six to the
discriminant valuation. The corresponding Kodaira types are
$I_0^*, I_n^*, IV^*, III^*, II^*$, respectively (with $I_n$,
$n\geq1$, the multiplicative types). We use the standard local
classification in characteristic zero
\cite[Chapter~IV]{SilvermanAdvanced}, \cite[\S\S4.5, 5.2, 5.4]{SchSh}.
The conductor exponent is zero at good reduction, one at
multiplicative reduction and two at additive reduction. Subtracting
the contribution of $B_E$ gives the last column.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Type of $E$ & $\Rpol$ & $\Theta$ & $\mathfrak f_E$ & $F_E$\\
\midrule
$I_0$ & 0 & 0 & 0 & 0\\
$I_n$ ($n>0$) & 1 & 0 & 1 & 1\\
$II,III,IV$ & 1 & 0 & 2 & 1\\
$I_0^*$ & 0 & 1 & 2 & 1\\
$I_n^*$ ($n>0$) & 1 & 1 & 2 & 2\\
$IV^*,III^*,II^*$ & 1 & 1 & 2 & 2\\
\bottomrule
\end{tabular}
\end{center}
Thus $F_E=\Rpol+\Theta$. The correction in the conductor compensates
exactly for the twist in \eqref{eq:primitive}.

\begin{theorem}[Geometric Szpiro inequality and comparison of defects]\label{thm:szpiro}
Let $E/K$ have nonconstant $j$-invariant, put $J=j(E)/1728$,
and let $(M,s,t)$ be given by \eqref{eq:primitive}.
There is an injective morphism
\begin{equation}\label{eq:szpiroinclusion}
 \M^2(-F_E)\simeq M(-\Rpol)\hookrightarrow\Omega_X^1.
\end{equation}
With $Q_J$ as in \eqref{eq:Q}, the elliptic defect satisfies
\begin{equation}\label{eq:szpiro}
 \deH(E)=\dpH(s,t)=\daH(J)-\deg_H Q_J .
\end{equation}
In particular
\[
 \deg_H\Dmin(E)\le6\bigl(\deg_H F_E+c_H^{\mathrm{abc}}(X)-\deg_H Q_J\bigr)
                  \le6\bigl(\deg_H F_E+m_H(\Omega_X^1)\bigr).
\]
\end{theorem}

\begin{proof}
Substituting $F_E=\Rpol+\Theta$ into the isomorphism
$\M^2\simeq M(\Theta)$ established in \eqref{eq:twist},
we obtain
\[
  \M^2(-F_E)\simeq M(-\Rpol).
\]
Since $(s,t)$ is primitive,
Proposition~\ref{prop:weighted} gives the injection
$M(-\Rpol)\hookrightarrow\Omega_X^1$.

Using the identity $\Dmin(E)=\Dpol+6\Theta$
from \eqref{eq:twist} and $F_E=\Rpol+\Theta$, we obtain
\[
\begin{aligned}
 \deH(E)
 &=\tfrac16\deg_H\Dmin(E)-\deg_H F_E\\
 &=\tfrac16\deg_H\Dpol-\deg_H\Rpol\\
 &=\dpH(s,t).
\end{aligned}
\]
By Theorem~\ref{thm:comparison}, the cubic defect
$\dpH(s,t)$ equals $\daH(J)-\deg_H Q_J$,
which proves \eqref{eq:szpiro}.

The first inequality follows from the definition
of $c_H^{\mathrm{abc}}(X)$.
The second follows from the effectivity of $Q_J$
and the bound
$c_H^{\mathrm{abc}}(X)\leq m_H(\Omega_X^1)$
given by Proposition~\ref{prop:abc}.
\end{proof}

When $X$ is a curve of genus $g$, the bound
$\deg\Dmin(E)\le6(\deg F_E+2g-2)$ recovers the theorem of
Hindry and Silverman \cite[Theorem~5.1, (30), pp.~434--436]{HS}.
Their proof uses the Riemann--Hurwitz formula for $j$
and the local reduction types.

The identification of the two invertible subsheaves
of the cotangent bundle reduces the study of the elliptic
defect to that of primitive cubic equations, without further
reference to the reduction types of elliptic curves.
A quadratic twist may change both the minimal discriminant
and the corrected conductor, but it leaves their normalized
difference unchanged.

The divisor $Q_J$ measures exactly the loss in passing
from the $abc$ defect of the rational function $J$ to
the elliptic defect. This loss depends only on the
multiplicities in the fibres of $J$ over $0$ and $1$.
In particular, the elliptic defect depends only on the
$j$-invariant, and the degree of $Q_J$ provides a
curve-specific improvement of the uniform Szpiro bound.

An elliptic curve realizes the constant
$c_H^{\mathrm{abc}}(X)$ if and only if $J$ is optimal
for the geometric $abc$ inequality and $Q_J=0$.
The theorem thus characterizes equality in the
elliptic bound in terms of the geometry of the
marked fibres of a rational function.

\subsection{The Kodaira--Spencer map and logarithmic pullback}

We now compare the differential forms associated
with elliptic curves, primitive cubics and admissible
triples, and identify the elliptic form with the
Kodaira--Spencer map. 

We retain the notation introduced above. In the local trivializations of $\M$ given by
the invariant differentials of minimal Weierstrass
equations, the rational form giving the injection 
\eqref{eq:szpiroinclusion} of Theorem \ref{thm:szpiro} is
\begin{equation}\label{eq:KS}
  \kappa_E=\frac{2s_E\,dt_E-3t_E\,ds_E}{s_E^3+t_E^2}
          =\tau^{-1}\kappa
          =\frac{st}{\tau \gamma}\,\alpha .
\end{equation}
Indeed, the two terms in $d\tau$ cancel, and the last equality is
\eqref{eq:forms} for Tan's triple. The factors $\tau^{-1}$ and
$st/\gamma$ describe how the forms change under the isomorphism
in \eqref{eq:szpiroinclusion} and the first map in \eqref{eq:factor},
respectively. All three forms span the line generated by $dJ$
at the generic point of $X$.

Over the smooth locus of the elliptic fibration,
the Kodaira--Spencer map is the morphism
$\M^{\otimes 2}\to\Omega_X^1$ induced by the
Gauss--Manin connection and the Hodge filtration.
In the local trivialization of $\M$ given by the
invariant differential of the Weierstrass equation,
this morphism is represented, up to a nonzero
constant, by $\kappa_E$.
 For the universal equation $(2y)^2=4w^3-Uw-V$, Hain's connection
formula \cite[Proposition~19.6]{Hain} gives the coefficient from the
invariant differential to the complementary de Rham class as
\[
 \frac32\,\frac{2U\,dV-3V\,dU}{U^3-27V^2}=-\frac1{12}\kappa_E,
 \qquad U=-12s_E,\quad V=-8t_E .
\]
The classes of $dw/(2y)$ and $w\,dw/(2y)$ pair to a nonzero
constant, as is seen by taking a residue at infinity. Projection
modulo the Hodge line therefore gives the stated identification by
duality. The formula is algebraic over $\QQ$ and hence applies over
$k$. For a complex semistable family the logarithmic Higgs field
gives the inclusion after twisting by the negative of the reduced
bad divisor, first away from codimension two and then on $X$
\cite[pp.~291--293]{VZ}. See also \cite[Theorem~1]{Sz} on curves
and \cite{Kim} for the relation to $abc$ inequalities.

\begin{remark} The pole orders of \eqref{eq:KS} correspond to the local
calculation of Hindry and Silverman
\cite[(32)--(34), Table~1]{HS}.
The use of the Kodaira--Spencer map to establish
Szpiro inequalities already appears in the work of
Pesenti and Szpiro \cite[\S2.2]{PS}.
Their effective conductor is compared with $F_E$
in Appendix~\ref{sec:ps}.
\end{remark}

\begin{remark}[Counting the three fibres on a curve]\label{rem:klo}
For a complex base curve, the inequality $\deH(E)\le\daH(J)$
is implicit in Kloosterman's proof
\cite[Definitions~5.1 and~6.1, proof of Proposition~6.2 in the preprint]{Klo}.
To see this, take his star-minimal twist. Its singular fibres have
types $I_n$ with $n>0$, $II,III,IV$ and possibly $I_0^*$.
Write $m$ for the number of multiplicative fibres and
$n_2,n_3,n_4,n_6$ for the numbers of the other four types in this
order. Let $d=\deg j$ and let $N_j$ count the points above
$0,1728,\infty$ under $j$. His count gives
\[
  N_j\le\tfrac56 d+\tfrac23 n_2+\tfrac12 n_3+\tfrac13 n_4+m.
\]
The minimal discriminant has degree $d+2n_2+3n_3+4n_4+6n_6$,
and $\deg F_E=m+n_2+n_3+n_4+n_6$. Subtracting the bound from $d$
gives $d-N_j\ge\deH(E)$, with $d-N_j=\daH(J)$. The condition
called $(3,2)$-type there is exactly $Q_J=0$. It differs from
the further condition of having no branch values outside the
marked set, which enters the Riemann--Hurwitz bound.
\end{remark}

\section{Equality and semistable attainment}\label{sec:optimum}

We have proved $\deH(E)\le c_H^{\mathrm{abc}}(X)$ for every $E$ by passing
from a minimal equation to Tan's triple. We now go from a given
triple to a split cubic. The underlying idea is the classical
construction of Frey \cite{Frey}, also discussed in
\cite[Chapter~VIII, Proposition~11.5 and Remark~11.7]{SilvermanArithmetic}.
There are two useful choices of roots. The first preserves the
defect of every triple, while the second guarantees semistability.

\subsection{Preserving each defect}

Let $(a,b,c)$ be an admissible triple of sections
of a line bundle $L$, with $a+b=c$.
Consider the cubic equation $x(x-a)(x+b)=0$
in the total space of $L$.
The differences between its three roots are,
up to sign, precisely $a,b,c$.
Translating $x$ by $(a-b)/3$ gives a cubic $w^3+3sw+2t$ with
\[
 s=-\frac{a^2+ab+b^2}{9},\qquad
 t=\frac{(b-a)(2a+b)(a+2b)}{54}.
\]
Thus the coefficient line bundle $M$ of the cubic
is $L$, since $s$ and $t$ are sections of $L^2$
and $L^3$, respectively. Expansion and differentiation give
\begin{equation}\label{eq:split}
 \begin{aligned}
 s^3+t^2&=-\frac{a^2b^2c^2}{108},\\
 2s\,dt-3t\,ds&=-\frac{abc}{18}(a\,db-b\,da).
 \end{aligned}
\end{equation}
At any prime dividing $abc$ the first coefficient $s$ is a unit.
This follows by setting $a=0$, $b=0$ or $b=-a$ in its expression.
Hence $s,t$ have no common divisorial zero and the pair is
primitive. Here $\Rpol=R$ and $\kappa=6\alpha$ for the
\emph{original} triple. In particular
$\dpH(s,t)=\daH(a,b,c)$.

To use these very sections as roots in a Weierstrass model
with Hodge bundle $N$, we would need $N^2\simeq L$. To work without this assumption,
divide the roots by $-b$ in the function field.

Put $f=-a/b$. This change from $a/c$ permutes the three
marked values and leaves the defect unchanged. The zeros of $f$, the poles
of $f$, and the zeros of $1-f$ are precisely $A,B,C$, respectively,
with their multiplicities. We consider the Legendre curve
\begin{equation}\label{app:eq:legendre}
 E_f:\qquad y^2=x(x-1)(x-f).
\end{equation}

At a pole of $f$ the Legendre equation must be rescaled to become
integral. The parity of the pole order determines the reduction type.

Let $\Theta$ be the reduced sum of the prime components of $B$ whose
multiplicity in $B$ is odd.
\begin{proposition}[Transfer by the Legendre family]\label{app:prop:legendre}
The curve $E_f$ is non-isotrivial and its divisors satisfy
\begin{equation}\label{app:eq:legendrediv}
 \Delta_{\min}(E_f)=2(A+B+C)+6\Theta,\qquad F_{E_f}=R+\Theta.
\end{equation}
Consequently,
\begin{equation}\label{app:eq:transfer}
 \frac{\deg_H\Delta_{\min}(E_f)}{6}-\deg_H F_{E_f}
 =\deg_H L-\deg_H R.
\end{equation}
Moreover, $E_f$ is semistable in codimension one if and only if $\Theta=0$.
\end{proposition}
\begin{proof}
The Weierstrass invariants of \eqref{app:eq:legendre} are
$c_4=16(1-f+f^2)$ and $\Delta=16f^2(1-f)^2$. In particular,
$j(E_f)=256(1-f+f^2)^3/(f^2(1-f)^2)$ is a nonconstant rational
function of $f$, so $E_f$ is non-isotrivial.

Fix a prime divisor $P$ of $X$, and let $v$ be its normalized
valuation and $\varpi$ a uniformizer. We work over the discrete
valuation ring at $P$; its residue characteristic is zero. We use the usual classification of
minimal Weierstrass equations and their Kodaira types
\cite[Chapter IV]{SilvermanAdvanced}, with types understood
geometrically after passing to a strict henselization if necessary.

If $v(f)>0$, write $e=v(f)$. The displayed Legendre equation is
integral, $c_4$ is a unit, and $v(\Delta)=2e$. The equation is minimal
and the reduction has type $I_{2e}$. The same argument applies when
$v(1-f)=e>0$. If both $f$ and $1-f$ are units, then the equation has
good reduction.

It remains to consider a pole of $f$, say $v(f)=-e$ with $e>0$.
In the equation $y^2=x^3-(1+f)x^2+fx$, make the change
$x=\varpi^{-2q}X_1$, $y=\varpi^{-3q}Y_1$, where
$q=\lceil e/2\rceil$. The resulting equation is integral.
\[
 Y_1^2=X_1^3-\varpi^{2q}(1+f)X_1^2+\varpi^{4q}fX_1.
\]
Its invariants $c_4'$ and $\Delta'$ satisfy
\[
 \begin{aligned}
 v(c_4')&=4q-2e,\quad
 v(\Delta')&=12q-4e.
 \end{aligned}
\]
If $e$ is even, these valuations are $0$ and $2e$. If $e$ is odd,
they are $2$ and $2e+6$. In both cases the equation is minimal,
since $v(c_4')<4$ prevents a further scaling that would lower the
discriminant valuation. The valuation of $j$ is $-2e$. Hence the
reduction is multiplicative of type $I_{2e}$ in the even case,
and of type $I_{2e}^*$ in the odd case.

At every prime of $R$ outside $\Theta$, the coefficient of $F_{E_f}$ is
one, and at every prime of $\Theta$ it is two. The latter primes have
additive reduction of type $I_{2e}^*$ with $e>0$, not $I_0^*$.
There are no other primes of bad reduction. This proves both divisor
identities in \eqref{app:eq:legendrediv}, as well as the semistability
assertion. Since $A+B+C\sim 3L$, taking degrees gives
$\deg_H\Delta_{\min}(E_f)/6=\deg_H L+\deg_H \Theta$ and
$\deg_H F_{E_f}=\deg_H R+\deg_H \Theta$. Subtraction proves
\eqref{app:eq:transfer}.
\end{proof}

The corrections at odd poles have cancelled. In fact, the local scaling
in the proof gives the Hodge line bundle
$\OO_X((B+\Theta)/2)$, since the invariant differential is multiplied
by $\varpi^{-\lceil e/2\rceil}$ in passing to a minimal frame at a pole
of order $e$. Its square twisted by $-F_{E_f}$ is $L(-R)$.
For related local computations for Legendre families over finite
fields see \cite[Proposition~2.2]{Gri}.

The preceding construction also characterizes the defects
obtained when the full two-torsion is rational.

\begin{proposition}[Full rational two-torsion]\label{rem:full2}
The set of elliptic defects of curves over $K$ with nonconstant
$j$-invariant and full rational two-torsion is exactly the set
of $abc$ defects of admissible triples. In particular its maximum
is $c_H^{\mathrm{abc}}(X)$.
\end{proposition}
\begin{proof}
Proposition~\ref{app:prop:legendre} realizes each $abc$ defect
by a Legendre curve. Conversely, let $E$ have full rational
two-torsion. Write a short Weierstrass equation as
\[
 y^2=(x-r_1)(x-r_2)(x-r_3),\qquad r_i\in K.
\]
Put $d=r_2-r_1$ and $f=(r_3-r_1)/d$. The substitution
$x=r_1+du$, $y=dv$ gives
$
 v^2=d\,u(u-1)(u-f).$
Thus $E$ is a quadratic twist of $E_f$. In particular $f$ is
nonconstant since $j(E)$ is nonconstant. By \eqref{eq:szpiro}
the elliptic defect depends only on $j$, so
$\deH(E)=\deH(E_f)=\daH(f)$.
The maximum exists by Section~\ref{sec:abcgeom}.
\end{proof}

\subsection{Removing the parity obstruction}

To make all poles even one can square the parameter of the Legendre
curve. The old fibre $f=1$ is now joined by the fibre $f=-1$,
which is the zero divisor of $a-b$. Its multiplicities determine
the change of defect. We first do this entirely in terms
of triples.

\begin{lemma}[The fourth fibre]\label{lem:square}
Let $D=\divi(a-b)$. The triple $(a^2,-b^2,c(a-b))$ in $L^2$
is admissible and satisfies
\begin{equation}\label{eq:square}
 \daH(a^2,-b^2,c(a-b))=\daH(a,b,c)+\deg_H(D-D_{\red}).
\end{equation}
In particular $D$ is reduced whenever $(a,b,c)$ attains $c_H^{\mathrm{abc}}(X)$.
\end{lemma}
\begin{proof}
The four sections $a,b,a+b,a-b$ define distinct members of the
same pencil, since $a/b$ is nonconstant and $2$ is invertible.
No two share a prime component. Now $a^2-b^2=c(a-b)$, so the
new radical is $R+D_{\red}$ and the new height is $2h$.
Since $\deg_H D=h$, subtraction gives \eqref{eq:square}.
For an optimal triple the left side cannot exceed $\daH(a,b,c)$.
Ampleness of $H$ then gives $D=D_{\red}$.
\end{proof}

Let us now prove Theorem~\ref{thm:main}, which establishes
the equality of the optimal constants in the geometric
$abc$ and Szpiro inequalities, and shows that the
elliptic maximum is attained by an elliptic curve with
full rational two-torsion, semistable in codimension one.
\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:abc} and the integrality argument in
Section~\ref{sec:abcgeom}, we may fix a triple attaining $c_H^{\mathrm{abc}}(X)$.
Theorem~\ref{thm:szpiro} gives $\cell\le c_H^{\mathrm{abc}}(X)$.
Consider the elliptic curve over $K$ obtained in a rational trivialization
of $L$ from
\begin{equation}\label{eq:frey}
           E^{\mathrm{sq}}\colon\quad y^2=x(x-a^2)(x-b^2).
\end{equation}
Here $x$ and $y$ have weights $L^2$ and $L^3$. Its three nonzero
two-torsion points are rational. Scaling by $b$ gives the Legendre
parameter $(a/b)^2$, so the $j$-invariant is nonconstant.

To check minimality and semistability directly, the invariants
in local trivializations of $L$  are
\[
 c_4=16(a^4-a^2b^2+b^4),\qquad
 \Delta_E=16a^4b^4(a-b)^2(a+b)^2 .
\]
At each prime dividing $\Delta_E$ the invariant $c_4$ is a unit,
as is seen by reducing modulo the unique vanishing factor.
At every other prime $\Delta_E$ is a unit. The equation is therefore
minimal, with good or multiplicative reduction at every prime.
It follows that
\begin{equation}\label{eq:freydiscs}
 \begin{aligned}
 \Dmin(E^{\mathrm{sq}})&=4A+4B+2C+2D,\\
 F_{E^{\mathrm{sq}}}=\mathfrak f_{E^{\mathrm{sq}}}&=R+D_{\red}.
 \end{aligned}
\end{equation}
The discriminant has degree $12h$. By Lemma~\ref{lem:square},
$\deH(E^{\mathrm{sq}})=2h-r-\deg_H D_{\red}=c_H^{\mathrm{abc}}(X)$.
This proves equality and semistable attainment. Finally
$\mathfrak f_E\ge F_E$ for all $E$, with equality for
\eqref{eq:frey}, proving the assertion for the usual conductor.
\end{proof}

\begin{corollary}\label{cor:three}
The maximum over all primitive cubics exists, and
\begin{equation}\label{eq:three}
              c_H^{\mathrm{abc}}(X)=\cprim=\cell\le m_H(\Omega_X^1).
\end{equation}
\end{corollary}
\begin{proof}
The upper bound for primitive cubics is \eqref{eq:comparison}.
The split cubic in \eqref{eq:split} has the defect of its initial
triple and so realizes $c_H^{\mathrm{abc}}(X)$ for an optimal triple.
\end{proof}

We denote the common value of these three optimal constants by $c_H(X)$.

The four singular fibres of the Legendre family with square
parameter on the projective line have types $I_2,I_2,I_4,I_4$,
one of Beauville's configurations, listed in
\cite[Corollary~2.5]{Shi}.
In \eqref{eq:frey} the same construction works for any $L$ on $X$.
It produces a split cubic. Attainment by an irreducible cubic
requires a separate argument, which we give below for a complete
intersection  $X$.

\section{Computing the common constant for some varieties}\label{sec:optimal}
We now prove Theorem~\ref{thm:values}. By \eqref{eq:three},
it suffices to bound the defect of an admissible triple
and exhibit a triple attaining the bound. To refine the estimate
$h-r\leq m_H(\Omega_X^1)\leq\mmax(\Omega_X^1)$
from Proposition~\ref{prop:abc}, we use two properties
of the associated twisted one-form: its proportionality
to $df$ over $k(X)$, and, on simple abelian varieties,
the linear independence of its coefficients in a basis
of global one-forms.

\subsection{A criterion for a cyclic Picard group}
\label{app:vanishing}

Assume in this subsection that $\Pic(X)=\ZZ H$ and
$h^0(X,\OO_X(H))\geq2$.

\begin{proposition}\label{app:prop:criterion}
Suppose that for every nonzero section $\theta$ of
$\Omega_X^1(H)$ and every nonconstant rational function
$f\in k(X)$, the rational two-form with values in $\OO_X(H)$
given by $\theta\wedge df$ is nonzero. Then
$
 c_H(X)=-2H^n.
$\\
If $H^0(X,\Omega_X^1(H))=0$, we moreover have
$m_H(\Omega_X^1)=-2H^n$.
\end{proposition}

\begin{proof}
Write $L(-R)\simeq\OO_X(-\ell H)$ for an admissible
triple $(a,b,c)$. The injection \eqref{eq:fundamental}
corresponds to a nonzero section $\beta$ of
$\Omega_X^1(\ell H)$. In a rational trivialization of $L$,
the formula \eqref{eq:alpha} reads
$
 \alpha=\frac{a}{bc}\,d(b/a).
$
The morphism \eqref{eq:fundamental} is obtained by restricting
the rational morphism defined by $\alpha$ to $L(-R)$.
Hence the section \(\beta\) of \(\Omega_X^1(\ell H)\) is, in a rational 
trivialization of \(\mathcal O_X(\ell H)\), a nonzero rational multiple of \(d(b/a)\). It follows that
$\beta\wedge d(b/a)=0.$

If $\ell\leq1$, choose a nonzero section $u$ of
$\OO_X((1-\ell)H)$ by taking a power of a nonzero
section of $\OO_X(H)$. Then $\theta=u\beta$ is a
nonzero section of $\Omega_X^1(H)$ satisfying
$
 \theta\wedge d(b/a)=0,
$
contrary to the hypothesis, since $b/a$ is nonconstant.
Thus $\ell\geq2$. Since \(L(-R)\simeq\mathcal O_X(-\ell H)\), we obtain
$\daH(a,b,c)=\deg_H L(-R)
=-\ell H^n\leq-2H^n.$

If $H^0(X,\Omega_X^1(H))=0$, the same multiplication
argument applies to every invertible subsheaf of
$\Omega_X^1$, so $m_H(\Omega_X^1)\leq-2H^n$.

For the reverse bound, observe that every nonzero effective
divisor has class a positive multiple of $H$, by ampleness
and the Picard hypothesis. Consequently, the zero divisor
of any nonzero section of $\OO_X(H)$ is reduced and
irreducible. A decomposition with multiplicities would
contradict the primitivity of $H$. Choose two independent
sections $a,b$ of $\OO_X(H)$ and put $c=a+b$.
Their zero divisors are pairwise distinct, since sections
of the same line bundle with the same divisor are
proportional. Being irreducible, these divisors have no
common component. The triple is admissible and $R\sim3H$.
This gives $\deg_H L-\deg_H R=-2H^n$.
The equality for $m_H$ in the vanishing case follows
from the injection \eqref{eq:fundamental}.
\end{proof}

We remark that, as the proof shows, the construction of an optimal example only requires \(h^0(X,\mathcal O_X(H))\geq2\); global generation of \(\mathcal O_X(H)\) is not needed. The pencil generated by \(a\) and \(b\) may have a nonempty base locus, but it has no fixed divisorial component.

For the applications below, we explain how to verify the hypothesis
of Proposition~\ref{app:prop:criterion} using differential forms.
Since $k$ has characteristic zero and is algebraically closed,
$df\neq0$ for every nonconstant $f\in k(X)$.
Thus, if $\theta\wedge df=0$, the two one-forms are linearly
dependent over $k(X)$: in a rational trivialization of
$\OO_X(H)$ we have $\theta=v\,df$ for some $v\in k(X)^*$.
It follows that
\[
 \theta\wedge d\theta
 =v\,df\wedge dv\wedge df=0.
\]
Although $d\theta$ is computed in a local or rational
trivialization, the vanishing of this expression does not depend
on the trivialization. Indeed, replacing $\theta$ by $w\theta$
multiplies $\theta\wedge d\theta$ by $w^2$.
Consequently, a section for which $\theta\wedge d\theta$ is
nonzero cannot satisfy $\theta\wedge df=0$ for any nonconstant
rational function $f$. The converse is not needed.

\subsection{Smooth complete intersections}\label{sec:ci}
Let $X\subset\PP^N$ be a smooth complete nondegenerate intersection of dimension $n\geq2$, with $\Pic(X)=\ZZ H$,
where $H$ is the hyperplane class. 
We first compute the rank-one bound $m_H(\Omega_X^1)$, then use Tan's formula to
realize it with an irreducible cubic.

\begin{theorem}\label{thm:ci}
For such an $X$ one has
$ c_H(X)=m_H(\Omega_X^1)=-2H^n.$
 In particular, every admissible triple satisfies
$h-r\leq -2H^n.$
\end{theorem}

\begin{proof}
Let the defining degrees be $d_1,\ldots,d_s$. Twisting the conormal
sequence gives
\[
 0\to\bigoplus_i\OO_X(t-d_i)\to
 \Omega_{\PP^N}^1(t)|_X\to\Omega_X^1(t)\to0.
\]
The first term has vanishing $H^1$ for every $t$, since a complete
intersection of dimension at least two is arithmetically Cohen--Macaulay.
For $t\leq0$, the restricted Euler sequence gives
$H^0(X,\Omega_{\PP^N}^1(t)|_X)=0$. For $t=1$, the map
$H^0(X,\OO_X^{N+1})\to H^0(X,\OO_X(1))$ is injective by nondegeneracy,
so the same vanishing holds. Consequently
$H^0(X,\Omega_X^1(t))=0$ for every $t\leq1$.

In particular $H^0(X,\Omega_X^1(H))=0$. Since hyperplane sections
supply independent sections of $\OO_X(H)$,
Proposition~\ref{app:prop:criterion} proves all the assertions.
\end{proof}

The vanishing results used in the proof belong to
the classical theory of twisted differential forms
on complete intersections \cite{BR}.
The optimal $abc$ bound obtained here is independent
of the sign of the canonical class. 
For instance, on a smooth hypersurface of degree ten in $\PP^4$
the canonical class is $5H$. The slope \(\mu_H(\Omega_X^1)\) is \(50/3\), 
whereas the optimal constant \(c_H(X)\) is \(-20\).

\begin{example}[An irreducible cubic from Tan's construction]\label{ex:tan}
Combining Proposition~\ref{prop:weighted} with Theorem~\ref{thm:ci}
gives
\begin{equation}\label{eq:discsharp}
 \deg_H\Dpol\leq6\deg_H \Rpol-12H^n.
\end{equation}
To see that this inequality is optimal even for integral cubic models,
choose two general
hyperplane sections $a,b$ and let $c=a+b$, with all three reduced
and irreducible. Denote their zero
divisors by $A,B,C$, respectively. Set \(s=ab\) and \(t=ab^2\). This choice, motivated by Tan's correspondence \cite[Proposition 1.2]{Tan}, gives the cubic equation
\begin{equation}\label{eq:tanexample}
 w^3+3ab\,w+2ab^2=0.
\end{equation}
Indeed, after removing the common factor $a^2b^3$ from the triple
$((ab)^3,(ab^2)^2,(ab)^3+(ab^2)^2)$, one recovers $(a,b,c)$.
Its coefficient line bundle is $M=\OO_X(H)$. The cubic is
irreducible by the Eisenstein criterion at the generic point
of $A$, since $b$ is a unit there. The orders of $ab$ and $ab^2$
at $A$ are $(1,1)$, and at $B$ they are $(1,2)$, so the pair is
primitive. The discriminant factor is
$(ab)^3+(ab^2)^2=a^2b^3(a+b)$. Consequently
$\Dpol=2A+3B+C$, of degree $6H^n$, and $\Rpol=A+B+C$ has degree
$3H^n$. This proves equality in \eqref{eq:discsharp}.

We now show that this example also attains equality in the bound 
\eqref{eq:indexbound} for the degree of the index divisor \(I\).
 At \(A\), the equation \(w^3=-ab(3w+2b)\) gives \(v_A(w)=1/3\), 
 since \(v_A(w)>0\) and \(b\) is a unit. Thus the ramification index at \(A\) is three.  
 At $B$ and $C$ the discriminant exponents
are odd, so \eqref{eq:discindex} forces simple ramification there.
It also gives
\[
             B_3=A,\qquad B_2=B+C,\qquad I=B .
\]
Here $u=0$ in Corollary~\ref{cor:index}, and $Q_J=0$ because both
$A$ and $B$ are reduced for $J=a/c$. The right side of
\eqref{eq:indexbound} is $(5+2-6)H^n=H^n=\deg_H I$.
Thus a single integral model realizes both equalities.
\end{example}

\paragraph{Minimal elliptic discriminants.}
Theorems~\ref{thm:main} and~\ref{thm:ci} give the sharp inequality
\begin{equation}\label{eq:szpiroCI}
 \deg_H\Dmin(E)\leq6\deg_H F_E-12H^n.
\end{equation}
Besides the semistable realization in \eqref{eq:frey}, 
equality can also be attained by an elliptic curve with no nonzero rational point of order two.
 Take the
primitive cubic \eqref{eq:tanexample} with $M=\OO_X(H)$ and
$\Rpol\sim3H$. Choose a general hyperplane divisor $\Theta$. Since
$M(\Theta)=\OO_X(2H)$ has a square root, the converse construction in Section~\ref{sec:szpiro} gives
an elliptic curve with $\Dmin(E)=\Dpol+6\Theta$ and
$F_E=\Rpol+\Theta\sim4H$. Thus $\deg_H\Dmin(E)=12H^n$ and equality holds
in \eqref{eq:szpiroCI}. The curve is non-isotrivial because the
ratio $s^3/t^2=a/b$ of its primitive coefficients is nonconstant. 
Multiplying the two coefficients by the square and cube of the same
nonzero element preserves irreducibility over $K$ by rescaling the
cubic variable.

\paragraph{Comparison with restriction to a curve.}
Assume $n\geq2$ and $H$ is very ample. Let $C\subset X$ be a general
complete intersection of $n-1$ members of $|H|$. In restricting the
minimal Weierstrass coefficients of  \(E\) to $C$, we can avoid the
codimension-two loci where their generic divisorial orders or the
local reduction types change, and arrange transverse intersections
with the discriminant components. Thus the minimal discriminant and
the divisor $F_E$ of the restricted elliptic curve have degrees
$\deg_H\Dmin(E)$ and $\deg_H F_E$, respectively. The restricted
$j$-invariant is nonconstant for a general $C$. By adjunction,
$2g(C)-2=K_X\cdot H^{n-1}+(n-1)H^n$. Applying the refined inequality
of Hindry and Silverman to this curve gives
\begin{equation}\label{eq:szpirorestriction}
 \deg_H\Dmin(E)\leq
 6\bigl(\deg_H F_E+K_X\cdot H^{n-1}+(n-1)H^n\bigr).
\end{equation}
On a smooth complete intersection of multidegree $(d_1,\ldots,d_s)$
with its hyperplane polarization, the correction inside the parentheses
is $(\sum_i(d_i-1)-2)H^n$. The intrinsic inequality
\eqref{eq:szpiroCI} replaces it by $-2H^n$, with the same divisor
$F_E$. The improvement is strict whenever some $d_i>1$.

Thus the improvement for the discriminant degree is
$6\sum_i(d_i-1)H^n$. In the next two cases the common constant
improves even on the rank-one cotangent bound itself.

\subsection{Simple abelian varieties}\label{sec:abelian}

Let $X$ be a simple complex abelian variety. In this subsection we
write $g=\dim X\ge2$.
Since $\Omega_X^1$ is trivial, $m_H(\Omega_X^1)=0$ and
Proposition~\ref{prop:abc} gives $h-r\leq 0$. To improve this bound,
fix an admissible triple and put $N=\OO_X(R)\otimes L^{-1}$.
The differential $\alpha$ in \eqref{eq:alpha} gives a section of
$\Omega_X^1\otimes N$. Contracting with invariant vector fields
produces sections of $N$. The essential point is their independence.

\begin{theorem}\label{thm:ab}
For every admissible triple on $X$, the line bundle $N$ is ample and $h^0(X,N)\geq g$. In particular,
\begin{equation}\label{eq:ab}
 N^g\geq g!\,g,\qquad
 h-r\leq -(g!\,g)^{1/g}(H^g)^{(g-1)/g}.
\end{equation}
\end{theorem}
\begin{proof}
Contraction gives a linear map $T_0X\to H^0(X,N)$. Put $f=a/c$.
Since $a\,db-b\,da=-c^2df$, a nonzero vector in the kernel
would give an invariant vector field annihilating $f$. On the open locus where the function is regular, its derivative
along the associated one-parameter analytic subgroup is zero. Thus the
function is invariant under that subgroup. Its Zariski closure is a
positive-dimensional algebraic subgroup. Invariance extends to this
closure, since the stabilizer of a rational function under translations
is closed (equivalently, use the graph of the map to $\PP^1$).
Simplicity of $X$ would force the function to be constant. This proves
injectivity and the bound on $h^0$.

In particular $N$ is nontrivial and effective. Every nonzero effective
divisor on a simple abelian variety is ample. Riemann--Roch and the
vanishing of higher cohomology for ample line bundles give
$h^0(X,N)=N^g/g!$. The first inequality follows. For the second, use
$h-r=-N\cdot H^{g-1}$ and the Khovanskii--Teissier inequality
\cite[Corollary~1.6.3 (ii)]{LazarsfeldI}, which gives
$(N\cdot H^{g-1})^g\geq N^g(H^g)^{g-1}$ since both classes are ample.
\end{proof}

The same argument applies to any line bundle $N$ for which a
nonzero section of $\Omega_X^1\otimes N$ is generically proportional
to the differential of a nonconstant rational function. In particular
one can take $N=\OO_X(\Rpol)\otimes M^{-1}$ for primitive cubics
and $N=\OO_X(F_E)\otimes\M^{-2}$ for elliptic curves, by
\eqref{eq:forms} and \eqref{eq:KS}. To see the link with Gauss maps
\cite{Abramovich,Weissauer}, translate the tangent hyperplanes
of a general fibre of $f=a/c$ to the origin at its smooth points
away from the base locus. Their normal covectors, up to scale,
are the values of the projectivized differential in $\PP(T_0^*X)$.
A linear relation among the contracted sections would put all these
covectors, as the fibre varies, in a fixed hyperplane. The argument
above rules this out without requiring a finiteness statement for
the Gauss map of an individual fibre.

For a principal polarization there is a gap between the number
of sections of the polarization and the lower bound in
Theorem~\ref{thm:ab}. When $[H]$ generates $\NS(X)$, this forces
the class of $N$ to be at least twice $[H]$.

\begin{corollary}\label{cor:ppav}
For a principally polarized complex abelian variety
$(X,H)$ of dimension $g\geq2$ with $\NS(X)=\ZZ[H]$,
one has
$
 c_H(X)=-2H^g.
$ 
In particular,
\begin{equation}\label{eq:szpiroab}
 \deg_H\Delta_{\min}(E)\leq6\deg_H F_E-12H^g,
\end{equation}
and the inequality is sharp even among elliptic curves semistable in
codimension one.
\end{corollary}

\begin{proof}
Fix an admissible triple and put $N=\OO_X(R)\otimes L^{-1}$.
Since $\NS(X)=\ZZ[H]$, the variety $X$ is simple.  
 By Theorem~\ref{thm:ab}, $N$ is ample.
Write $N\equiv mH$ with $m>0$. Then \eqref{eq:ab} and
$H^g=g!$ give $m^g\geq g$, hence $m\geq2$.

Thus $h-r=-mH^g\leq-2H^g$. By Theorem~\ref{thm:main} the same upper bound
$-2H^g$ holds for the elliptic defect.

To realize equality, choose two distinct translates
$\Theta_1,\Theta_2$ of the theta divisor by points
of $X[2]$. Here the theta divisor is the unique member of $|H|$.
These divisors are reduced and irreducible
since $\NS(X)=\ZZ[H]$. Distinct two-torsion points give distinct
translates, since the polarization is principal.
By the polarization homomorphism, $2\Theta_i\sim2H$, so we can choose sections
$a,b$ of $\OO_X(2H)$ with zero divisors
$2\Theta_1$ and $2\Theta_2$, respectively,
and put $c=a+b$.
For this triple, $h=2H^g$ and $r\leq4H^g$,
since $R\leq\Theta_1+\Theta_2+\operatorname{div}(c)$.
The bound $h-r\leq-2H^g$ forces $r=4H^g$,
which proves the value of $c_H(X)$.
Proposition~\ref{app:prop:legendre} supplies an elliptic curve $E_{-a/b}$
with the same normalized defect. The pole divisor of $-a/b$ is
$2\Theta_2$, so the parity divisor $\Theta$ in
\eqref{app:eq:legendrediv} is zero.
Thus $E_{-a/b}$ is semistable in codimension one, and realizes equality
in \eqref{eq:szpiroab}. This proves all assertions.
\end{proof}

In particular $c_H(X)=-2g!$, whereas $m_H(\Omega_X^1)=0$.
By Corollary~\ref{cor:three}, the sharp discriminant bound
\eqref{eq:discsharp} holds here as well with $n=g$. For irreducible
cubics the term $3c_H(X)$ in the bound \eqref{eq:indexbound} is $-6g!$.

\subsection{Fano threefolds}\label{sec:fano}
Let $X$ be a smooth complex Fano threefold of Picard number one,
with ample generator $H$ of its Picard group. Write $-K_X=iH$,
where $i$ is the Fano index. The condition $h^0(X,\OO_X(H))\geq2$
holds for all such threefolds. Indeed Kodaira vanishing, Riemann--Roch
and $(-K_X)\cdot c_2(X)=24$ give
\[
 h^0(X,\OO_X(H))=\frac{(i+1)(i+2)}{12}H^3+1+\frac{2}{i}>1.
\]
Jahnke and Radloff \cite[Proposition 1.1 and the theorem in the
introduction]{JR} show that $H^0(X,\Omega_X^1(H))$ vanishes except
possibly on the index-one families $V_{18}$ and $V_{22}$, of genera
$10$ and $12$, respectively. As in the introduction, $V_d$ denotes a prime Fano threefold
with $H^3=d$ and $-K_X=H$. Proposition~\ref{app:prop:criterion}
therefore gives the common constant, as well as $m_H$, outside
these two families.

For $X=V_{18}$, the same authors show that the space of sections of
$\Omega_X^1(H)$ is one-dimensional and that a nonzero section
$\theta$ satisfies $\theta\wedge d\theta\not\equiv0$.
If there were a nonconstant rational function $f$ with
$\theta\wedge df=0$, the computation following
Proposition~\ref{app:prop:criterion} would give
$\theta\wedge d\theta=0$. Since every nonzero section
of $\Omega_X^1(H)$ is a scalar multiple of $\theta$,
the hypothesis of that proposition is satisfied.

\begin{corollary}\label{app:cor:fano18}
For every smooth prime Fano threefold $X=V_{18}$ of genus $10$,
$
 m_H(\Omega_X^1)=-18,\,\,
 c_H(X)=-36.
$
In particular, every non-isotrivial elliptic curve over $k(X)$
satisfies the sharp inequality
$\deg_H\Delta_{\min}(E)\leq6\deg_H F_E-216$.
\end{corollary}
\begin{proof}
The value of $c_H(X)$ follows from
Proposition~\ref{app:prop:criterion}, since $H^3=18$. The existence of a nonzero
section of $\Omega_X^1(H)$ gives $m_H(\Omega_X^1)\geq-H^3$.
There are no untwisted holomorphic one-forms on a Fano variety.
There are also no sections of $\Omega_X^1(\ell H)$ for $\ell<0$, since
multiplication by a nonzero section of $\OO_X(-\ell H)$ would yield an
untwisted one-form. This proves $m_H(\Omega_X^1)=-H^3$.
\end{proof}

On $V_{18}$ there exists an invertible subsheaf of the
cotangent bundle of degree $-18$, but its generic fibre cannot
be generated by the differential of a rational function.
This is a different obstruction from the independence
of derivatives on abelian varieties.

\paragraph{Genus twelve.}
Let $X=V_{22}$. As in the proof of Corollary~\ref{app:cor:fano18},
$m_H(\Omega_X^1)\leq-H^3$.
To verify the hypothesis of Proposition~\ref{app:prop:criterion},
suppose that there exist a nonzero section $\theta$ of
$\Omega_X^1(H)$ and a nonconstant $f\in k(X)$ such that
$\theta\wedge df=0$. The computation following that proposition
gives $\theta\wedge d\theta=0$.

The section $\theta$ has no divisorial zeros. Indeed, if its
divisorial zero locus were a nonzero effective divisor
$D\sim mH$ with $m\geq1$, dividing by the canonical section
of $\OO_X(D)$ would give a nonzero section of
$\Omega_X^1((1-m)H)$, contradicting the vanishing
for twists at most zero proved above.
Consider the kernel $\mathcal F$ of the morphism
$T_X\to\OO_X(H)$ defined by $\theta$. It is a saturated
rank-two subsheaf of $T_X$, and is closed under the Lie bracket
by the Frobenius condition $\theta\wedge d\theta=0$.
It thus defines a codimension-one foliation.
Since $\theta$ has no divisorial zeros, its normal line bundle
$(T_X/\mathcal F)^{**}$ is $\OO_X(H)$.
Taking determinants gives
$K_{\mathcal F}=K_X\otimes\OO_X(H)\simeq\OO_X$,
where $K_{\mathcal F}=\det(\mathcal F^*)$.

By Loray, Pereira and Touzet \cite[Theorem~8.1]{LPT}, this forces
$X\simeq X_{\rm MU}$ and $\mathcal F$ is induced by an action of
the affine group. Therefore, on every $V_{22}$ not isomorphic
to $X_{\rm MU}$, the hypothesis of Proposition~\ref{app:prop:criterion}
is satisfied, and the common constant is $-2H^3=-44$.

On $X=X_{\rm MU}$ let $G=\operatorname{Aut}^0(X)\simeq
\operatorname{PGL}_2(\CC)$ and let $B$ be a Borel subgroup.
On the open orbit $G/A_5$, the rational quotient $q$ by $B$ is
induced by Klein's icosahedral map
$B\backslash G\simeq\PP^1\to\PP^1/A_5$.
Rogers \cite[\S7.8]{Rogers} (see also
\cite[\S3.3.9, pp.~120--122]{RogersThesis}) describes $q$ as the ratio of the cube of a quadratic and the square
of a cubic in anticanonical coordinates. On the open orbit each fibre is a single
$B$-orbit. Its multiplicity is the ramification index of the
icosahedral map, since $G\to G/A_5$ is \'etale and
$G\to B\backslash G$ is smooth. The three exceptional indices are
$3,2,5$, and the unique boundary divisor $Z$ lies over the last
branch value \cite[Fig.~19]{Rogers}.

Normalize the branch values to $0,\infty,1$, respectively.
The pencil has class at most $6H$, while the fibre over $1$
contains a prime divisor with multiplicity five as well as $Z$.
Since every prime divisor has class a positive multiple of $H$,
the pencil has class $6H$ and $Z$ occurs with multiplicity one.
Thus the three fibres are
\begin{equation}\label{eq:MUfibres}
 q^*(0)=3D_2,\qquad q^*(\infty)=2D_3,\qquad q^*(1)=5D_1+Z,
\end{equation}
where $D_i\sim iH$ and $Z\sim H$. These fibre multiplicities reflect Klein's icosahedral relation, with the additional divisor \(Z\) arising from the boundary of the open orbit. The radical has class $7H$, so
$\daH(q)=(6-7)H^3=-22$. This proves equality with the cotangent bound.

\begin{corollary}\label{cor:MUoptimal}
Put \(S=\{0,1,\infty\}\). A nonconstant rational function \(f\) on \(X_{\rm MU}\) is called optimal if the admissible triple associated with \(f+(1-f)=1\) attains \(c_H(X_{\rm MU})\). Up to an automorphism of \(X_{\rm MU}\), the optimal rational functions are precisely those of the form \(\varphi\circ q\), where \(\varphi:\mathbb P^1\to\mathbb P^1\) is a nonconstant Belyi map with branch values in \(S\) and \(\varphi(S)\subseteq S\).
\end{corollary}
\begin{proof}
For an optimal $f$, the corresponding admissible triple has
$h-r=-H^3$. Since $\Pic(X)=\ZZ H$, we have
$L(-R)\simeq\OO_X(-H)$, and \eqref{eq:fundamental} gives
a nonzero section of $\Omega_X^1(H)$ whose generic fibre is
generated by $df$, by \eqref{eq:alpha}.
The preceding argument shows that the foliation defined by $df$
is induced by the affine group. Its image in $G$ is a connected
solvable subgroup of dimension two, hence conjugate to $B$.
After conjugation, $f$ is constant on general $B$-orbits, so
$f\in\CC(X)^B=\CC(q)$.

Write $f=\varphi\circ q$, $d=\deg\varphi$ and $T=\varphi^{-1}(S)$.
The composed pencil has class $6dH$. All fibres of $q$ outside $S$
are reduced. By \eqref{eq:MUfibres}, replacing
the fibres over $0,1,\infty$ by their reduced supports subtracts
$4H,4H,3H$, respectively. Thus the radical of $f$ has class $sH$
where $s\geq 6\#T-11$, with equality exactly when $S\subseteq T$.
The ramification over $S$ has degree $3d-\#T$. By Riemann--Hurwitz
this is at most $2d-2$, so $\#T\geq d+2$, with equality exactly
when all branch values lie in $S$. Hence
$\daH(f)/H^3=6d-s\leq-1$, with equality precisely under the two
stated conditions.
\end{proof}

Together, Theorem~\ref{thm:ci}, Corollary~\ref{cor:ppav} and the Fano
calculation above prove Theorem~\ref{thm:values}. In each case the
same value is attained in the semistable Szpiro inequality by
Theorem~\ref{thm:main}.

\section{Classical bounds and applications to pencils}\label{sec:classical}

We return to the elementary construction of
Proposition~\ref{prop:abc}. On a curve one can see exactly what
separates the defect of a given function from the genus bound.
In higher dimension the same construction gives a comparison with
known $abc$ inequalities and controls all nonreduced members of a
pencil at once.

\subsection{The inequality on a curve and Mason--Stothers}\label{sec:curves}
Let $C$ be a smooth projective curve of genus $g$, and let $f$ be a
nonconstant rational function on $C$. Write $L=f^*\OO_{\PP^1}(1)$,
$h=\deg f=\deg L$, and $R=(f^*\{0,1,\infty\})_{\mathrm{red}}$.
Pulling back the sections $u,v-u,v$ of $\OO_{\PP^1}(1)$ for
the affine coordinate $u/v$ gives an admissible triple.
Conversely, given such a triple $(a,b,c)$, the sections
$a$ and $c$ define a morphism $f=[a:c]:C\to\PP^1$.
Since $a$ and $c$ have no common zero, we have
$f^*\OO_{\PP^1}(1)\simeq L$, hence $\deg f=h$.
The zero divisors of $a,b,c$ are respectively the
fibres of $f$ over $0,1,\infty$.
Proposition~\ref{prop:abc} yields the classical
function-field $abc$ inequality
\begin{equation}\label{eq:curveabc}
 h\leq\deg R+2g-2.
\end{equation}
Let $\operatorname{Ram}(f)$ be the ramification divisor of $f$ and
let $\operatorname{Ram}_{\mathrm{out}}(f)$ be its part supported
away from the inverse image of $\{0,1,\infty\}$. The degree of the
remaining part is $3h-\deg R$. The Riemann--Hurwitz formula gives
\[
 \deg R+2g-2-h=\deg\operatorname{Ram}_{\mathrm{out}}(f).
\]
Thus equality holds precisely when every branch value of $f$
belongs to the three marked points, which is the familiar Belyi
condition.
The zero divisor of the morphism
$L(-R)\hookrightarrow\Omega_C^1$ of
Proposition~\ref{prop:abc} is precisely
$\operatorname{Ram}_{\mathrm{out}}(f)$.
In particular, this morphism is an isomorphism
if and only if $f$ satisfies the Belyi condition.

For the affine versions, take three nonzero coprime polynomials
in $n\ge1$ variables with $a_0+b_0=c_0$, of maximum total degree
$d>0$. Let $r_0$ be the degree of the square-free part of their
product. Homogenizing to degree $d$ gives an admissible triple
on $\PP^n$, since at least one member has degree $d$.
The radical has degree $r_0+\epsilon$, where $\epsilon=1$ if the
hyperplane at infinity occurs and $\epsilon=0$ otherwise.
By \eqref{eq:curveabc} for $n=1$ and Theorem~\ref{thm:ci}
for $n\ge2$, we obtain
\begin{equation}\label{eq:mason}
 d\le r_0+\epsilon-2\le r_0-1.
\end{equation}
This recovers Mason--Stothers \cite{Stothers,Mason} in one
variable and the result of Shapiro and Sparer
\cite[Theorem~1.2 with $r=3$]{SS} over $\CC$ in several variables.
If infinity does not occur, the stronger bound is $d\le r_0-2$.

\subsection{Comparison with Hsia--Wang and Noguchi}
For a very ample $H$ and $n\geq2$, the three-form, characteristic-zero
case of Hsia--Wang \cite[Theorem 1, p.~2880]{HW}, with the exceptional
set empty, gives
\begin{equation}\label{eq:HW}
 h-r\leq K_X\cdot H^{n-1}+nH^n.
\end{equation}
Their theorem also treats larger numbers of forms and positive
characteristic, using generalized Wronskians and projections to
projective space. We use only the case of two independent coordinates
$a,b$ and three linear forms $a,b,a+b$. The height in their notation
is the degree of the moving line bundle $L$. The three truncated
counts add up to $r$, since the three zero divisors have disjoint
supports in codimension one.
The inequality \eqref{eq:abc} implies \eqref{eq:HW}, as the following
argument shows. A general linear projection $p:X\to\PP^n$ is finite and
separable, with ramification divisor $D_p\sim K_X+(n+1)H$.
The determinant of the differential
$p^*\Omega_{\PP^n}^1\to\Omega_X^1$ vanishes along
$D_p$. By Cramer's rule, its rational inverse has
poles bounded by $D_p$ and therefore defines an
injection
$\Omega_X^1\hookrightarrow p^*\Omega_{\PP^n}^1(D_p)$.
 The Euler sequence then gives an injection
$p^*\Omega_{\PP^n}^1(D_p)
\hookrightarrow\OO_X(D_p-H)^{\oplus(n+1)}$.
Since $\OO_X(D_p-H)^{\oplus(n+1)}$ is $H$-semistable,
the preceding injection implies
\[
 \mmax(\Omega_X^1)\leq\deg_H(D_p-H).
\]
Using $D_p\sim K_X+(n+1)H$, we obtain
$
 \mmax(\Omega_X^1)\leq K_X\cdot H^{n-1}+nH^n.
$
Combining this estimate with \eqref{eq:abc}
gives Hsia and Wang's inequality \eqref{eq:HW}.

For instance, on an abelian variety with $H$ very ample, the two
bounds are $h-r\leq0$ and $h-r\leq nH^n$, respectively.

Noguchi's 1996 preprint \cite[Theorem 1.2]{NoguchiPre} already contains
higher-dimensional function-field second main theorems with truncation
depending on the rank of the differential. The correction there is expressed in terms of an auxiliary
divisor used for generalized Wronskians. See also his subsequent paper
\cite{Noguchi}.

\subsection{Logarithmic pullbacks and several hyperplanes}\label{sec:logmaps}

The three-point divisor on $\PP^1$ suggests a more general statement.
Let $Y$ be smooth and projective of dimension $m\geq1$, let $D$ be a
reduced simple-normal-crossings divisor on $Y$, and let
$f:X\dashrightarrow Y$ be dominant. Properness of $Y$ ensures that $f$
is defined in codimension one. We extend pullbacks of line bundles
uniquely from this open subset across the codimension-two complement.
Write $R=(f^*D)_{\mathrm{red}}$ for the reduced divisorial pullback.
\begin{proposition}\label{prop:logmaps}
There is a natural injective morphism
\begin{equation}\label{eq:logmaps}
 f^*\omega_Y(D)(-R)\hookrightarrow\Omega_X^m.
\end{equation}
Consequently $\deg_H f^*(K_Y+D)\leq\deg_H R+\mmax(\Omega_X^m)$.
\end{proposition}
\begin{proof}
Pull back a local generator of the line bundle of logarithmic top forms
$\omega_Y(D)$. At a prime divisor of $R$, with local parameter $t$, each
logarithmic factor pulled back from a component of $D$ is of the form
$e\,dt/t+du/u$, with $u$ a unit. The exterior product can contain $dt/t$
at most once and therefore has at worst a simple pole. It is regular at
the other divisors. The pullback is generically nonzero by dominance in
characteristic zero. Multiplying by the ideal of $R$ and extending over
codimension two gives \eqref{eq:logmaps}. The slope inequality follows.
\end{proof}
For $Y=\PP^m$, let $D$ be the union of $q\geq m+2$ hyperplanes in general
position, and assume $f$ is defined by a linear system in $L$ with no
fixed divisor. These hyperplanes have simple normal crossings and
$K_Y+D\sim(q-m-1)H_Y$. Writing $h=\deg_H L$ and denoting the degree of the reduced union of
all pullback divisors by $r$, we obtain from Proposition~\ref{prop:logmaps}
\begin{equation}\label{eq:hyperplanes}
 (q-m-1)h\leq r+\mmax(\Omega_X^m).
\end{equation}
The union here counts each prime divisor once even when several
hyperplanes pull back to divisors containing it. If the cotangent is
semistable, its exterior powers are semistable in characteristic zero,
and the last term is $\frac{m}{n}\deg_H K_X$.
For $X=\PP^n$ with its standard polarization, the vanishing
$H^0(\PP^n,\Omega_{\PP^n}^m(t))=0$ for $t\leq m$ gives the sharper
bound $(q-m-1)h\leq r-m-1$. It is sharp, because a general linear
projection pulls back the $q$ hyperplanes to distinct reduced
hyperplanes and has $h=1$. The vanishing follows from the exterior
Euler sequence (or the Bott formula). This recovers the optimal
constant $-2$ for the three-section case $m=1$.

We can say more for a map to $\PP^1$ by considering all its fibres
simultaneously.

\subsection{Total excess multiplicity of a pencil}\label{sec:pencils}
\begin{definition}[Total excess multiplicity divisor]\label{def:excess}
Let $a,b$ generate a pencil in $L$ with no fixed
divisor, and let $f:X\dashrightarrow\PP^1$ be its associated rational map. For each member indexed by $\lambda\in\PP^1$, write $F_\lambda$
for its effective divisor. Define the total excess multiplicity divisor by
\[
 M_f=\sum_{\lambda\in\PP^1}(F_\lambda-(F_\lambda)_{\mathrm{red}}).
\]
\end{definition}
The sum has finitely many nonzero terms, because a general member is
reduced in characteristic zero. The divisorial vanishing of the
section $a\,db-b\,da$ is precisely $M_f$. A component on which the
rational map is nonconstant has nonzero restricted differential at its
generic point, and on a component of multiplicity $e$ in a fibre the
order is $e-1$. The saturation of its image therefore gives an injection
$\OO_X(M_f)\otimes L^{-2}\hookrightarrow\Omega_X^1$.
This is the usual conormal formula for the foliation defined by a
pencil. See \cite[Example 2.4]{Druel}, the saturation formalism in
\cite{Campana}, and the explicit calculation in the plane in
\cite[\S6]{Alcantara}. We use it to obtain a numerical bound
on the entire pencil. In particular,
\begin{equation}\label{eq:pencil}
 \deg_H M_f\leq2\deg_H L+m_H(\Omega_X^1).
\end{equation}
If $D_1,\ldots,D_q$ are distinct members and $R$ is the reduced
divisor of their union, then $D_1+\cdots+D_q-R\leq M_f$, and hence
\begin{equation}\label{eq:qpencil}
 (q-2)\deg_H L\leq\deg_H R+m_H(\Omega_X^1).
\end{equation}
This recovers the case of $q$ marked points in Proposition~\ref{prop:logmaps},
with the rank-one bound, and \eqref{eq:pencil} controls the excess
multiplicity of the entire pencil. We will establish its optimality on
complete intersections in Section~\ref{sec:multiplefibres}.

\subsection{Multiple fibres of pencils}\label{sec:multiplefibres}
Let $X$ be a smooth complete intersection as in Theorem~\ref{thm:ci},
and consider a pencil in $|\ell H|$, $\ell\geq1$, without fixed divisorial
component. The total excess multiplicity divisor $M_f$ introduced in
Section~\ref{sec:pencils} satisfies an optimal bound.
\begin{corollary}\label{cor:sharpPencil}
For every pencil without fixed divisor in $|\ell H|$ one has
\begin{equation}\label{eq:sharpPencil}
 \deg_H M_f\leq 2(\ell-1)H^n.
\end{equation}
For each integer $\ell\geq1$ the bound is attained by a pencil of this
class.
\end{corollary}
\begin{proof}
The inequality is \eqref{eq:pencil} with the value $-2H^n$ of the
rank-one bound. Take two general sections $u,v$ of $\OO_X(H)$ with
reduced zero divisors and without common component. The pencil
$\langle u^\ell,v^\ell\rangle$ has total excess degree at least
$2(\ell-1)H^n$, contributed by the two indicated members, and the bound
forces equality. For $\ell=1$ the contribution is zero and every pencil
in this class attains the bound.
\end{proof}
\paragraph{Three entirely multiple members.}
The $abc$ inequality also gives an obstruction to equations of
Fermat type on a projective variety, or equivalently to certain
configurations of multiple fibres of a pencil. Consider a triple
$(a,b,c)$ as in Proposition~\ref{prop:abc}, with zero divisors $A,B,C$.
Suppose that every component of $A$, $B$ and $C$ has multiplicity
at least $e_1$, $e_2$ and $e_3$, respectively, where
$2\leq e_1\leq e_2\leq e_3$. Since the divisors have disjoint prime
supports, $\deg_H R\leq h(1/e_1+1/e_2+1/e_3)$. By the definition
of $c_H(X)$ we therefore have
\begin{equation}\label{eq:multiplesgeneral}
 h\left(1-\frac1{e_1}-\frac1{e_2}-\frac1{e_3}\right)\leq c_H(X).
\end{equation}
In particular, on any polarized variety with $c_H(X)<0$, the sum of
these three reciprocals must be strictly greater than one.

On the complete intersections of Theorem~\ref{thm:ci}, a pencil in
$|\ell H|$ has $h=\ell H^n$. Any three distinct members may be represented by
sections satisfying an additive relation after rescaling. If these
members are of the form $D_i=e_i E_i$ with $E_i$ effective, or more
generally have all their multiplicities at least $e_i$, then
\begin{equation}\label{eq:spherical}
 \frac1{e_1}+\frac1{e_2}+\frac1{e_3}\geq1+\frac{2}{\ell}>1.
\end{equation}
The integer triples with reciprocal sum greater than one are the
spherical signatures $(2,2,m)$ ($m\geq2$), $(2,3,3)$, $(2,3,4)$
and $(2,3,5)$. The corresponding lower bounds for $\ell$ are
$2m$, $12$, $24$ and $60$, respectively.

These are the orders of the familiar finite groups $G$ of
projective transformations of $\PP^1$ with three branch values.
The quotient map $\PP^1\to\PP^1/G$ has uniform local degrees
$e_i$ in those three fibres. Composing such a quotient with a
pencil of general hyperplane sections on $X$ realizes each lower
bound. For example, the identity
\[
 (u^2-v^2)^2+(2uv)^2=(u^2+v^2)^2
\]
produces three double members of a pencil in $|4H|$. In this
example the quotient is associated with the Klein four group.
Thus in all four cases the smallest possible degree of the pencil
is attained by composing a hyperplane pencil with the corresponding
quotient map. The lower bound comes from the same constant $-2H^n$
that governs the elliptic discriminant in \eqref{eq:szpiroCI}.

\appendix
\section{The effective conductor on a curve}\label{sec:ps}

The corrected conductor $F_E$ used in Theorem~\ref{thm:main}
is specified by Kodaira types. Pesenti and Szpiro
\cite[\S2.2, pp.~89--90]{PS} use a conductor defined by relative
differentials. We compare these two divisors here. This comparison
is independent of the proof of Theorem~\ref{thm:main}.

Let the base $X$ be a smooth projective curve $C$ and let $f:Y\to C$ be the
relatively minimal regular elliptic surface with section attached
to $E/k(C)$. Retain the hypothesis $j(E)\notin k$.
Write $\omega=\omega_{Y/C}$ and $\M=f_*\omega$. The canonical
bundle formula gives $\omega=f^*\M$, and relative duality gives
$R^1 f_*\OO_Y=\M^{-1}$ (see \cite[Theorem~6.8]{SchSh} for the canonical bundle formula).
\begin{definition}[Effective conductor]\label{def:effectiveconductor}
The effective conductor $\FPS$ (\emph{conducteur efficace}) of Pesenti and Szpiro
is defined by
\[
  \operatorname{im}\bigl(f_*\Omega^1_{Y/C}\longrightarrow f_*\omega\bigr)
             =\M(-\FPS).
\]
\end{definition}
The Pesenti--Szpiro Kodaira--Spencer map gives
$\M^2(-\FPS)\hookrightarrow\Omega_C^1$.
For general bounds on this conductor see \cite[Lemma~3.1]{PS}
and \cite[Theorem~1 and Corollary~4]{LS}. To compare the coefficients
at individual fibres we need the following calculation. The order of
$\kappa_E$ in \eqref{eq:KS} is taken in a minimal frame of $\M$ and
a regular local frame of $\Omega_C^1$.

\begin{proposition}\label{prop:effective}
At a good point the coefficient of $\FPS$ is zero. At a bad point $v$
it is
\begin{equation}\label{eq:PS}
       \operatorname{mult}_v\FPS=\max\{1,-\operatorname{ord}_v\kappa_E\}.
\end{equation}
In particular $\FPS\le F_E$. The difference $F_E-\FPS$ is the
reduced sum of the points of types $IV^*,III^*,II^*$ at which
$Q_J$ has positive coefficient.
\end{proposition}

\begin{proof}
At a good fibre the relative cotangent and dualizing sheaves coincide.
At a bad point work over $A=\OO_{C,v}$ with parameter $\pi$, and
write $Y$ also for the localized surface. Write $B=f^*(v)$ and
$Z=B-B_{\red}$. Choose a generator $\xi$ of $H^0(Y,\omega)$ over
$A$, which trivializes $\omega$. Let $\mathcal J$ denote the sheaf
image of $\Omega^1_{Y/C}\to\omega$. We first compute the sections
of $\mathcal J$, then determine which of them lift to sections of
$\Omega^1_{Y/C}$.

Locally the map to $\omega$ is given by wedging with $d\pi$, so its
image is the Jacobian ideal of $\pi$ times $\omega$. The ideal is
proper at a singular point of the fibre and contains $\pi$ everywhere.
For the latter assertion one may pass to the completed local ring.
At a normal crossing the equation is a unit times $x^iy^j$, allowing
$j=0$ at a smooth point of the support. The remaining singularities,
of types $II,III,IV$, have equations $y^2-x^3$, $x(y^2-x)$ and
$x(x^2-y^2)$ up to units and changes of coordinates
\cite[\S2.1 and p.~91]{PS}, \cite[Lemma~1]{LS}.
For any such weighted homogeneous equation $h$ there is an Euler
field $V$ with $V(h)=h$. For a unit $u$, $V(uh)=(u+V(u))h$
and $u+V(u)$ is a unit. This proves the containment and hence
$H^0(Y,\mathcal J)=\pi A\xi$.

The divisorial common factor of the coefficients of $d\pi$ has
divisor $Z$. Indeed, a component of multiplicity $e$ contributes
$e-1$ in characteristic zero. After division the two coefficients
are coprime in the regular local ring, so the kernel of wedging
with $d\pi$ is generated by this divided form. Trivializing the
base differential by $d\pi$ gives the exact sequences
\[
\begin{aligned}
 0&\longrightarrow\OO_Y(Z)\longrightarrow\Omega^1_{Y/k}
                         \longrightarrow\mathcal J\longrightarrow0,\\
 0&\longrightarrow\OO_Y(Z)/\OO_Y\longrightarrow\Omega^1_{Y/C}
                         \longrightarrow\mathcal J\longrightarrow0 .
\end{aligned}
\]
The second is the quotient of the first by $\OO_Y\,d\pi$.
Let $\partial$ denote the connecting map of the first sequence.
By naturality of the connecting maps, a section $\sigma$ of
$\mathcal J$ lifts to a global relative differential precisely when
\begin{equation}\label{eq:lift}
 \partial\sigma\in\operatorname{im}
 \bigl(H^1(Y,\OO_Y)\longrightarrow H^1(Y,\OO_Y(Z))\bigr).
\end{equation}

To test this condition on the generic fibre, observe that
\[
 H^1(Y,\OO_Y(Z))\longrightarrow H^1(Y,\OO_Y(B))
                      =\pi^{-1}H^1(Y,\OO_Y)
\]
is injective. Indeed, the quotient sheaf is $\OO_{B_{\red}}(B)$,
and restriction to it is surjective on sections. The section $\pi^{-1}$
trivializes $\OO_Y(B)$ and the proper connected reduced curve
$B_{\red}$ has only constant global functions. By duality
$H^1(Y,\OO_Y)$ is a free rank-one $A$-module. Thus the group
in which \eqref{eq:lift} is tested embeds in generic cohomology.

There $\partial$ is the Kodaira--Spencer map. In the frames $\xi$,
its dual and $d\pi$, its coefficient is a nonzero constant times
$\kappa_E/d\pi$ by \eqref{eq:KS} and the connection formula following
it. Consequently $\pi^m\xi$ lifts exactly when $m\ge1$ and
$m+\operatorname{ord}_v\kappa_E\ge0$. This gives \eqref{eq:PS}.

It remains to identify the discrepancy. Write $f_v$ for the
coefficient of $F_E$ at $v$. By \eqref{eq:szpiroinclusion},
$\operatorname{ord}_v\kappa_E\ge-f_v$. Thus \eqref{eq:PS} gives
equality of conductors when $f_v=1$, including at $I_0^*$.
When $f_v=2$ the type is $I_n^*$ for $n>0$, $IV^*$, $III^*$ or
$II^*$. In every case $J(v)$ is one of $0,1,\infty$.
The additive injection for $J$ is an isomorphism locally there,
since the derivative at a point of multiplicity $e$ has order
exactly $e-1$. By \eqref{eq:factor} and \eqref{eq:KS} the vanishing
order of \eqref{eq:szpiroinclusion} is therefore
$\operatorname{mult}_v Q_J$. In other words,
\[
       2+\operatorname{ord}_v\kappa_E=\operatorname{mult}_v Q_J .
\]
At $I_n^*$ with $n>0$ the invariant has a pole and this coefficient
is zero. At the remaining types \eqref{eq:PS} gives exactly the
claimed difference.
\end{proof}

\begin{example}[A fibre of type $IV^*$]\label{ex:PS}
Over $k(z)$ take $y^2=x^3+3z^4x+2z^4$. At zero the equation is
minimal with discriminant order eight and type $IV^*$.
Here $J=z^4/(1+z^4)$, so $\operatorname{mult}_0 Q_J=1$.
Equivalently $\kappa_E=-4\,dz/(z(1+z^4))$ has a simple pole.
The coefficient of $\FPS$ is one and that of $F_E$ is two.
\end{example}

\begin{corollary}\label{cor:PS}
On $C$ the maximum of $\deg\Dmin(E)/6-\deg\FPS$ over elliptic
curves with nonconstant $j$ is $c_H(C)$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:effective} gives $0\le F_E-\FPS\le Q_J$.
Thus \eqref{eq:szpiro} bounds this defect by $\daH(J)$.
The semistable curve in Theorem~\ref{thm:main} attains the bound
$c_H(C)$ since $\FPS=F_E$ in the semistable case.
\end{proof}

\section*{List of notation}
\phantomsection\label{sec:notation}
\begingroup
\footnotesize
\setlength{\columnsep}{6mm}
\newcommand{\notegroup}[1]{\par\addvspace{7pt}\noindent\textbf{#1}\par\nobreak\smallskip}
\newcommand{\entry}[2]{\par\noindent\hangindent=19mm\hangafter=1\makebox[19mm][l]{$#1$}#2\par}
\begin{multicols}{2}
\raggedright
\notegroup{General notation}
\entry{X,n}{Smooth projective variety and its dimension}
\entry{k,K}{Base field and function field $K=k(X)$}
\entry{H,K_X}{Ample divisor and canonical class}
\entry{\deg_H D}{$D\cdot H^{n-1}$}
\entry{\deg_H L}{$\deg_H c_1(L)$ for a line bundle $L$}
\entry{D_{\red}}{Reduced divisor supported on $D$}
\notegroup{Admissible triples (Def.~\ref{def:abc})}
\entry{L}{Line bundle of the triple}
\entry{a,b,c}{Sections of $L$ with $a+b=c$}
\entry{A,B,C}{Zero divisors of $a,b,c$}
\entry{R}{$(A+B+C)_{\red}$, the radical}
\entry{h,r}{Height $\deg_H L$ and radical degree $\deg_H R$}
\entry{\omega}{$a\,db-b\,da$ \eqref{eq:pencilForm}}
\entry{\alpha}{$\omega/(abc)$ \eqref{eq:alpha}}
\notegroup{Primitive cubics (Defs.~\ref{def:primitive} and~\ref{def:cubicdefect})}
\entry{M}{Coefficient line bundle}
\entry{s,t}{Sections of $M^2,M^3$, respectively}
\entry{S,T}{Zero divisors of $s,t$}
\entry{\Delta}{$s^3+t^2$, a section of $M^6$}
\entry{\Dpol}{$\divi(\Delta)$, with multiplicities}
\entry{\Rpol}{$(\Dpol)_{\red}$}
\entry{G,\gamma}{$\min(3S,2T)$ and its canonical section}
\entry{\eta}{$2s\,dt-3t\,ds$ \eqref{eq:weightedForm}}
\entry{\kappa}{$\eta/\Delta$ \eqref{eq:forms}}
\entry{J}{$s^3/\Delta$, equal to $a/c$ in \eqref{eq:tan}}
\entry{Q_J}{Correction divisor over $0$ and $1$ (Def.~\ref{def:correction})}
\notegroup{Normalized triple covers (Section~\ref{sec:weighted})}
\entry{B_2,B_3}{Reduced branch divisors for simple and total ramification}
\entry{I}{Index divisor \eqref{eq:discindex}}
\columnbreak
\notegroup{Elliptic curves (Section~\ref{sec:szpiro})}
\entry{E}{Elliptic curve over $K$ with $j(E)\notin k$}
\entry{\M}{Hodge line bundle}
\entry{s_E,t_E}{Coefficients in $y^2=w^3+3s_Ew+2t_E$}
\entry{J}{$j(E)/1728$}
\entry{\Dmin(E)}{Minimal discriminant divisor}
\entry{\mathfrak f_E}{Conductor divisor}
\entry{B_E}{Reduced sum of primes of types $II,III,IV,I_0^*$}
\entry{F_E}{$\mathfrak f_E-B_E$, the corrected conductor (Def.~\ref{def:elliptic})}
\entry{\FPS}{Effective conductor on a curve (Def.~\ref{def:effectiveconductor})}
\entry{\Theta,\tau}{Quadratic twist divisor and its canonical section (Def.~\ref{def:twist})}
\entry{\kappa_E}{$\tau^{-1}\kappa$, the Kodaira--Spencer form up to a scalar \eqref{eq:KS}}
\notegroup{Defects and optimal constants}
\entry{\daH}{$h-r$ (Def.~\ref{def:abc})}
\entry{\dpH}{$\deg_H M-\deg_H\Rpol$ \eqref{eq:cubdef}}
\entry{\deH}{$\tfrac16\deg_H\Dmin(E)-\deg_H F_E$}
\entry{c_H^{\mathrm{abc}}(X)}{Maximum over admissible triples}
\entry{\cprim}{Maximum over primitive cubics}
\entry{\cell}{Maximum over elliptic curves with nonconstant $j$}
\entry{c_H(X)}{Common value (Cor.~\ref{cor:three})}
\notegroup{Cotangent bundle and slopes (Section~\ref{sec:abcgeom})}
\entry{\Omega_X^1}{Cotangent bundle}
\entry{\mu_H}{Slope with respect to $H$}
\entry{\mmax}{Maximal Harder--Narasimhan slope}
\entry{m_H}{Largest degree of an invertible subsheaf (Def.~\ref{def:rankone})}
\notegroup{Applications}
\entry{N}{$\OO_X(R)\otimes L^{-1}$ in Section~\ref{sec:abelian}}
\entry{V_d}{Prime Fano threefold of degree $d$}
\entry{X_{\rm MU}}{Mukai--Umemura threefold}
\entry{F_\lambda}{Member of a pencil indexed by $\lambda$}
\entry{M_f}{Total excess multiplicity divisor (Def.~\ref{def:excess})}
\end{multicols}
\endgroup
\vfill
\paragraph{AI statement.}
Motivated by Tan's paper \cite{Tan}, the author began investigating
possible connections between triple covers and the $abc$ conjecture
several years ago. The subsequent research was carried out with
assistance from ChatGPT 6.2, which contributed significantly to the
discovery of mathematical results and their proofs. The author has
carefully reviewed, verified and clarified the mathematical arguments
and their exposition, and takes full responsibility for the contents
of this paper.


\bigskip
\noindent Xavier Roulleau\\
Univ Angers, CNRS, LAREMA, SFR MATHSTIC, F-49000 Angers, France\\
\noindent\texttt{\href{mailto:xavier.roulleau@univ-angers.fr}{xavier.roulleau@univ-angers.fr}}

\begin{thebibliography}{99}
\bibitem{Abramovich} D. Abramovich, Subvarieties of semiabelian varieties,
\emph{Compos. Math.} \textbf{90} (1994), 37--52.

\bibitem{Alcantara} C. R. Alc\'antara, J. Mozo-Fern\'andez,
Remarks on foliations on $\mathbb{CP}^2$ with a unique singular point,
\emph{Bull. Braz. Math. Soc. (N.S.)} \textbf{55} (2024), article 50.
\href{https://doi.org/10.1007/s00574-024-00426-3}{DOI}.

\bibitem{BartschJ} F. Bartsch, A. Javanpeykar,
Kobayashi--Ochiai's finiteness theorem for orbifold pairs of general type,
\emph{J. Inst. Math. Jussieu} \textbf{23} (2024), 2713--2732.
\href{https://doi.org/10.1017/S1474748024000094}{DOI}.

\bibitem{BR} P. Br\"uckmann, H.-G. Rackwitz,
$T$-symmetrical tensor forms on complete intersections,
\emph{Math. Ann.} \textbf{288} (1990), 627--635.

\bibitem{Campana} F. Campana, Orbifolds, special varieties and classification theory,
\emph{Ann. Inst. Fourier} \textbf{54} (2004), 499--630.
\href{https://doi.org/10.5802/aif.2027}{DOI}.

\bibitem{Druel} S. Druel, Some remarks on regular foliations with numerically
trivial canonical class, \emph{\'Epijournal G\'eom. Alg\'ebrique}
\textbf{1} (2017), article 4.
\href{https://doi.org/10.46298/epiga.2017.volume1.2057}{DOI}.

\bibitem{Frey} G. Frey, Links between solutions of \(A-B=C\) and elliptic curves, in \emph{Number Theory, Ulm 1987}, Lecture Notes in Math. \textbf{1380} (1989), 31--62. \href{https://doi.org/10.1007/BFb0086544}{DOI}.

\bibitem{Gri} R. Griffon, Analogue of the Brauer--Siegel theorem for Legendre elliptic curves, \emph{J. Number Theory} \textbf{193} (2018), 189--212. \href{https://arxiv.org/abs/1706.07728}{Preprint}.

\bibitem{Hain} R. Hain, Notes on the universal elliptic KZB connection, \emph{Pure Appl. Math. Q.} \textbf{16} (2020), 229--312. \href{https://doi.org/10.4310/PAMQ.2020.v16.n2.a2}{DOI}. \href{https://arxiv.org/abs/1309.0580}{Preprint}.

\bibitem{HS} M. Hindry, J. H. Silverman,
The canonical height and integral points on elliptic curves,
\emph{Invent. Math.} \textbf{93} (1988), 419--450. \href{https://webusers.imj-prg.fr/~marc.hindry/MarcJoe.pdf}{Author's copy}.

\bibitem{HW} L.-C. Hsia, J. T.-Y. Wang,
The ABC theorem for higher-dimensional function fields,
\emph{Trans. Amer. Math. Soc.} \textbf{356} (2004), 2871--2887.
\href{https://doi.org/10.1090/S0002-9947-03-03363-4}{DOI}.

\bibitem{JR} P.~Jahnke and I.~Radloff,
\emph{Fano threefolds with sections in $\Omega_V^1(1)$},
Math. Nachr. \textbf{280} (2007), 127--139.
\href{https://arxiv.org/abs/math/0310390}{arXiv:math/0310390}.
\href{https://doi.org/10.1002/mana.200410469}{DOI}.

\bibitem{Kim} M. Kim, ABC inequalities for some moduli spaces of log-general type,
\emph{Math. Res. Lett.} \textbf{5} (1998), 517--522.

\bibitem{Klo} R. Kloosterman, Extremal elliptic surfaces and infinitesimal Torelli, \emph{Michigan Math. J.} \textbf{52} (2004), 141--161. \href{https://doi.org/10.1307/mmj/1080837740}{DOI}. \href{https://arxiv.org/abs/math/0210386}{Preprint}.

\bibitem{LazarsfeldI} R. Lazarsfeld,
\emph{Positivity in Algebraic Geometry I},
Ergebnisse der Mathematik und ihrer Grenzgebiete,
vol. 48, Springer, Berlin, 2004.

\bibitem{LS} Q. Liu, T. Saito, Inequality for conductor and differentials of a curve over a local field, \emph{J. Algebraic Geom.} \textbf{9} (2000), 409--424. \href{https://www.math.u-bordeaux.fr/~qliu/articles/conduct-ineg.pdf}{Authors' copy}.

\bibitem{LPT} F. Loray, J. V. Pereira, F. Touzet,
Foliations with trivial canonical bundle on Fano 3-folds,
\emph{Math. Nachr.} \textbf{286} (2013), 921--940.
\href{https://doi.org/10.1002/mana.201100354}{DOI}.
\bibitem{Mason} R. C. Mason, \emph{Diophantine Equations over Function Fields},
London Mathematical Society Lecture Note Series 96, Cambridge University
Press, 1984.

\bibitem{NoguchiPre} J. Noguchi, Nevanlinna theory and rational points,
MSRI preprint (1996). \href{https://arxiv.org/abs/math/9604222}{arXiv:math/9604222}.

\bibitem{Noguchi} J. Noguchi, Nevanlinna--Cartan theory and a Diophantine
 equation over function fields, \emph{J. Reine Angew. Math.} \textbf{487}
 (1997), 61--83. Corrigendum, \textbf{497} (1998), 235.

\bibitem{PY} J. V. Pereira, S. Yuzvinsky, Completely reducible hypersurfaces in a pencil, \emph{Adv. Math.} \textbf{219} (2008), 672--688. \href{https://w3.impa.br/~jvp/py-ren2.pdf}{Authors' copy}.

\bibitem{PS} J. Pesenti, L. Szpiro, In\'egalit\'e du discriminant pour les
pinceaux elliptiques \`a r\'eductions quelconques,
\emph{Compos. Math.} \textbf{120} (2000), 83--117.
\href{https://doi.org/10.1023/A:1001736823128}{DOI}.

\bibitem{Rogers} J. Rogers, K-polystability of smooth Fano
$\mathrm{SL}_2$-threefolds, preprint (2022).
\href{https://arxiv.org/abs/2201.04097}{arXiv:2201.04097}.

\bibitem{RogersThesis} J. A. Rogers,
\emph{K-stability of complexity one $G$-varieties},
Ph.D. thesis, University of Manchester, 2021.
\href{https://pure.manchester.ac.uk/ws/files/213185468/FULL_TEXT.PDF}{Thesis}.

\bibitem{Roulleau} X. Roulleau, The $abc$ conjecture over $\QQ$
and orders in $\QQ(\sqrt[3]{2})$, manuscript (2026).

\bibitem{SerreLocal}
J.-P. Serre,
\emph{Local Fields},
Graduate Texts in Mathematics, vol.~67,
Springer-Verlag, New York, 1979.

\bibitem{SchSh} M. Sch\"utt, T. Shioda, Elliptic surfaces, \emph{Adv. Stud. Pure Math.} \textbf{60} (2010), 51--160. \href{https://arxiv.org/abs/0907.0298}{Preprint}.

\bibitem{SS} H. N. Shapiro, G. H. Sparer, Extension of a theorem of Mason,
\emph{Comm. Pure Appl. Math.} \textbf{47} (1994), 711--718.

\bibitem{Shi} T. Shioda, The \(abc\)-theorem, Davenport's inequality and elliptic surfaces, \emph{Proc. Japan Acad. Ser. A Math. Sci.} \textbf{84} (2008), 51--56. \href{https://doi.org/10.3792/pjaa.84.51}{DOI}.

\bibitem{SilvermanAdvanced} J. H. Silverman,
\emph{Advanced Topics in the Arithmetic of Elliptic Curves},
Graduate Texts in Mathematics 151, Springer, 1994.

\bibitem{SilvermanArithmetic} J.~H. Silverman,
\emph{The Arithmetic of Elliptic Curves}, second edition,
Graduate Texts in Mathematics, vol.~106, Springer, Dordrecht, 2009.

\bibitem{Stothers} W. W. Stothers, Polynomial identities and Hauptmoduln,
\emph{Quart. J. Math. Oxford Ser. (2)} \textbf{32} (1981), 349--370.

\bibitem{Sz} L. Szpiro, Discriminant et conducteur des courbes elliptiques, \emph{Ast\'erisque} \textbf{183} (1990), 7--18. \href{https://www.numdam.org/item/AST_1990__183__7_0/}{Article}.

\bibitem{Tan} S.-L. Tan, Triple covers on smooth algebraic varieties,
\emph{AMS/IP Stud. Adv. Math.} \textbf{29} (2002), 143--164.

\bibitem{TanZhang} S.-L. Tan, D.-Q. Zhang, The determination of integral closures
and geometric applications, \emph{Adv. Math.} \textbf{185} (2004), 215--245.
\href{https://arxiv.org/abs/math/0310467}{arXiv:math/0310467}.

\bibitem{VZ} E. Viehweg, K. Zuo, Arakelov inequalities and the uniformization
of certain rigid Shimura varieties, \emph{J. Differential Geom.}
\textbf{77} (2007), 291--352.
\href{https://doi.org/10.4310/jdg/1191860396}{DOI}.

\bibitem{Weissauer} R. Weissauer, On subvarieties of abelian varieties with
 degenerate Gauss mapping, preprint (2011).
\href{https://arxiv.org/abs/1110.0095}{arXiv:1110.0095}.
\end{thebibliography}
\end{document}